\documentclass[11pt]{article}
\newcommand{\papertitle}{Sharp stability across a rank-three Pl\"ucker 2-sum}
\newcommand{\runningtitle}{Pl\"ucker stability \enspace / \enspace Rank-three cuts}
\newcommand{\printedtitle}{Sharp stability across a rank-three Pl\"ucker 2-sum}
\pdftrailerid{}
\usepackage[letterpaper,hmargin=1.03in,top=1.02in,bottom=1.03in,headheight=15pt,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,tikz,fancyhdr,titlesec}
\usepackage[font=small,labelfont=bf,format=plain]{caption}
\usepackage{enumitem}
\definecolor{ink}{HTML}{192F42}
\definecolor{sea}{HTML}{006960}
\definecolor{rust}{HTML}{A74024}
\definecolor{mist}{HTML}{EAF4F2}
\definecolor{slate}{HTML}{455C71}
\usepackage[pdfencoding=auto,psdextra,colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea]{hyperref}
\hypersetup{pdfauthor={Adam Guetz},pdftitle={\papertitle},
  pdfsubject={Weighted Pluecker participation on the positive Grassmannian}}
\titleformat{\section}{\color{ink}\Large\sffamily\bfseries}{\textcolor{sea}{\thesection}}{0.65em}{}
\titleformat{\subsection}{\color{sea}\large\sffamily\bfseries}{\thesubsection}{0.65em}{}
\titleformat{\subsubsection}{\color{ink}\normalsize\sffamily\bfseries}{\thesubsubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.1ex plus 1ex minus .2ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .7ex minus .2ex}{.68ex}
\titlespacing*{\subsubsection}{0pt}{1.3ex plus .65ex minus .2ex}{.45ex}
\setlist{leftmargin=*,itemsep=.35ex,topsep=.5ex}
\newtheoremstyle{statement}{7pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\eps}{\varepsilon}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\dd}{\mathrm d}
\newcommand{\NN}{\mathcal N}
\newcommand{\bfone}{\mathbf 1}
\newcommand{\calK}{\mathcal K}
\newcommand{\pp}{\mathcal P}
\newcommand{\kk}{\mathcal H}

\newcommand{\highlight}[1]{\par\smallskip\begingroup\noindent\setlength{\fboxsep}{7pt}\colorbox{mist}{\parbox{\dimexpr\linewidth-14pt\relax}{\centering #1}}\par\endgroup\smallskip}
\newcommand{\parthead}[1]{\subsubsection*{#1}}
\newcommand{\paperbegin}{%
  \title{\vspace{-2.5em}\sffamily\bfseries\color{ink}\printedtitle}
  \author{Adam Guetz\thanks{Learned Response Labs. ORCID
   \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}.
   Correspondence to \href{mailto:learnedresponselabs@gmail.com}{\texttt{learnedresponselabs@gmail.com}}.
   See ``A note on process'' for authorship and review status.}}
  \date{December 22, 2026}
  \maketitle\vspace{-1.15em}}
\newcommand{\processnote}{%
\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software and other artifacts of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
operating adversarially: results were reviewed in multi-model audits, each system
checking work produced by the other. The author designed and directed the research
program. The accompanying computations have the specific roles described in the text.

The decision to circulate this paper, and the judgment that the process behind it
makes the results worth a referee's time, are the author's. The results are
offered as proof candidates pending external review. No priority claim is made.

\medskip\noindent{\small\textcopyright\ 2026 Adam Guetz. Text and original figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The accompanying software is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.}}

\begin{document}
\paperbegin

\begin{abstract}
For the ordered 2-sum of two rank-two uniform matroids, how much
weighted Pl\"ucker participation can a plane retain as it moves away
from the maximizer? The stability coefficient exceeds
$.605098595402946\ldots$ at arbitrary positive external conductances, and
this constant is best possible. It is the limit for two equal blocks of
growing size with unit weights. For equal unit blocks of any size at least
four the sharp coefficient is a tangent limit. For $U_{2,4}$
and $U_{2,5}$ a finite displacement along an asymmetric direction lowers
the ratio. We identify the unique minimizing plane by an algebraic system.
As both sizes grow with fixed positive ratio, the sharp coefficients
converge to a variational problem on two intervals. Equal sizes uniquely
minimize the limiting coefficient. At every other ratio the tangent
prediction is strictly too large.
\end{abstract}

\section{The sharp coefficient at a cut}\label{sec:introduction}
Let $M=U_{2,m}\oplus_2 U_{2,n}$ with $N_1=m-1$ and $N_2=n-1$ ordinary labels in consecutive blocks, $N_i\ge2$. The two markers are removed. The bases are precisely the triples meeting both blocks. For positive external conductances $w_j$ use the nonnegative unit Pl\"ucker vector $p$ of a plane in the ordinary closure of the positive cell. Define
\[
 H(p)=\sum_{I\text{ basis}}\sqrt{\prod_{j\in I}w_j}\,p_I,\qquad
 F=\max H(p)^2=H(u)^2,\qquad
 C_*=\inf_{p\ne u}\frac{1-H(p)^2/F}{1-\ip pu^2}.
\]
Here $u$ is the unique maximizing wedge, constructed below. The ratio measures the loss of squared height relative to the loss of squared overlap with $u$.

For a uniform cell the sharp spectral gap can be approached by rotating
two axes of the maximizing plane \cite{quantitative,stability}. The weighted sign kernel also describes the maximizing plane on a single uniform block \cite{boundary}. A
2-sum adds a constraint. The choice of how much of a basis lies on one
side is shared by the two blocks. Varying both sides moves the common
vector of the frame. A sharp calculation must optimize that vector and
distinguish a tangent inequality from its extension to a finite distance.

Without the support and sign conditions, the maximum of $H$ over unit simple
vectors is the comass of a constant-coefficient form \cite{HL}. Euclidean
distance problems on subvarieties of the Grassmannian, including matroid
strata, are studied in \cite{FHR} by counting complex critical points. Here
the objective is linear in the Pl\"ucker vector, positivity is imposed and
the question is how fast the height falls away from its maximum. The frame in
Section~\ref{sec:lines} is a positive real case of the decomposition of a
subspace at a cut in \cite[Theorem 3.1]{Villacis}, where the relation to
2-sums is also explained.

\begin{theorem}[Sharp weighted estimate]\label{thm:weights}
Let $\lambda_0=.394901404597053\ldots$ be the number defined in
Section~\ref{sec:minimum}. For all $m,n\ge3$ and all positive external
conductances, $u$ is unique, lies in the cell, and
\[
 H(p)/H(u)\le\lambda_0+(1-\lambda_0)\ip pu,\qquad
 C_*>1-\lambda_0=.605098595402946\ldots .
\]
The constant cannot be increased. The same estimates hold when the two
rank-two flats retain one common point in addition to their ordinary
labels. Every connected rank-three tree of uniform matroids in a positive
order has $C_*\ge1/2$.
\end{theorem}

\begin{theorem}[Finite unit-weight cuts]\label{thm:finite}
For $m=n\ge4$ the sharp coefficient equals the best tangent ratio. It is
approached only at the optimizing plane, and
\[
 C_*=1-\lambda_0+\frac{c_0}{(m-1)^2}+O(m^{-4}),\qquad
 c_0=1.0216390036\ldots .
\]
For $m=n=6$ it is $1-\lambda_*$, where $\lambda_*$ is the quartic root
isolated in Section~\ref{sec:quartic}. For $(m,n)=(4,5)$ the
sharp coefficient is $1-\lambda$ at the unique solution of the boxed
system in Section~\ref{sec:algebraic}. A unique plane distinct from $u$
attains it, in the interior of the cell.
\end{theorem}

\begin{center}
\begin{tabular}{@{}lrrl@{}}
\toprule
$(m,n)$ & Best tangent ratio & Global coefficient & How attained\\
\midrule
$(6,6)$ & $.648730195935$ & $.648730195935$ & Tangent limit\\
$(4,5)$ & $.706900673591$ & $.706887996509$ & Interior minimum\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[Unit-weight limit]\label{thm:limit}
If $m,n\to\infty$ with $m/n\to R\in(0,\infty)$, then $C_*$ tends to
the variational quantity $C_\infty(R)$ of Section~\ref{sec:domain}.
It is invariant under $R\mapsto1/R$ and
\[
 C_\infty(R)\ge C_\infty(1)=0.60509859540294696\ldots
\]
with equality only for $R=1$. Write $C_T(R)$ for the limiting best
tangent ratio. At symmetry $C_T=C_\infty$. At every other ratio
$0<C_T-C_\infty<.001$, and a finite variation realizes the global
minimum. When the ratio of sizes diverges, $C_*\to2/3$ even if the
smaller size stays fixed.
\end{theorem}

The two panels of Figure~\ref{fig:steps} show the effect of a surviving cubic term.
They sample admissible curves. Their minima are upper bounds on the
sharp coefficients. The lower bounds require separate global estimates.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\sffamily\footnotesize]
\begin{scope}[x=11pt,y=1.90pt]
\node[font=\sffamily\bfseries\small,anchor=west] at (-13,24) {Seven labels \quad $10^3x$};
\fill[mist] (-13,0) rectangle (3,-15);
\foreach \j in {-10,0,10}{
 \node[slate,left] at (-13,\j) {$\j$};
 \draw[slate!25] (-13,\j)--(3,\j);
}
\foreach \j in {-12,-9,-6,-3,0,3}{
 \node[slate,below] at (\j,-15) {$\j$};
 \draw[slate!50] (\j,-15) -- (\j,-14.2);
}
\draw[slate,dashed] (-13,0)--(3,0);
\draw[sea,line width=1.25pt] plot[smooth] coordinates {
(-13,7.70) (-12,2.48) (-11,-1.97) (-10,-5.65) (-9,-8.55) (-8,-10.69)
(-7,-12.05) (-6,-12.64) (-5,-12.47) (-4,-11.52) (-3,-9.79) (-2,-7.30)
(-1,-4.04) (0,0.00) (1,4.81) (2,10.39) (3,16.74)};
\fill[white,draw=sea,line width=.9pt] (0,0) circle (2pt);
\fill[rust] (-6,-12.64) circle (2.3pt);
\end{scope}
\begin{scope}[shift={(114pt,0pt)},x=13.54pt,y=.190pt]
\node[font=\sffamily\bfseries\small,anchor=west] at (-2,240) {Limit at $R=2$ \quad $10^3\epsilon$};
\fill[mist] (-2,0) rectangle (11,-150);
\foreach \j in {-100,0,100}{
 \node[slate,left] at (-2,\j) {$\j$};
 \draw[slate!25] (-2,\j)--(11,\j);
}
\foreach \j in {-2,0,2,4,6,8,10}{
 \node[slate,below] at (\j,-150) {$\j$};
 \draw[slate!50] (\j,-150) -- (\j,-142);
}
\draw[slate,dashed] (-2,0)--(11,0);
\draw[sea,line width=1.25pt] plot[smooth] coordinates {
(-2,135.38) (-1,61.59) (0,0.00) (1,-49.37) (2,-86.53) (3,-111.47)
(4,-124.20) (4.5,-125.98) (5,-124.70) (6,-112.99) (7,-89.08)
(8,-52.97) (9,-4.66) (10,55.82) (11,128.46)};
\fill[white,draw=sea,line width=.9pt] (0,0) circle (2pt);
\fill[rust] (4.5,-125.98) circle (2.3pt);
\end{scope}
\end{tikzpicture}\par\vspace{2pt}
\caption{Each plot shows $10^6(\text{deficit ratio}-\text{tangent limit})$. Circles show the limits at zero. Dots mark $x=-.006$ on the curve of Section~\ref{sec:localize} and $\epsilon=.0045$ on that of Section~\ref{sec:cubic}. Shading marks improvement.}\label{fig:steps}
\end{figure}

\parthead{How to read the proof}
Sections~\ref{sec:geometry} and~\ref{sec:allweights} construct the
maximizer and give a first estimate uniform in the conductances.
Sections~\ref{sec:tangents}--\ref{sec:unequal} solve the finite problems.
Sections~\ref{sec:limit}--\ref{sec:computations} develop and bound the
limiting problem, including the effects of nearly equal and very unequal
sizes. Section~\ref{sec:general} treats rank-three trees, and
Section~\ref{sec:sharp} proves the sharp bound for all weights and the
statement on equal blocks.
Decimal endpoints of inequalities are rational. Some global sign
tests use finite polynomial or interval calculations. The accompanying
programs and their roles are described in Section~\ref{sec:verification}.

\section{Frames and two tests for the loss}\label{sec:geometry}

\subsection{Two lines and one common vector}\label{sec:lines}
For an interior plane both block projections have rank two. The opposite kernels give two pure lines. Orthogonalizing the remaining vector gives the unit wedge
\[
 p=(c,0)\wedge(X_1,-X_2)\wedge(0,d),\qquad
 \|c\|=\|d\|=\|X\|=1,\quad X=(X_1,X_2),\quad X_1\perp c,\ X_2\perp d .
\]
The two sectors are $(c\wedge X_1)\otimes d$ and $c\otimes(d\wedge X_2)$. We may take $c,d>0$ and all ordered two-row minors positive, by these factorizations and the orientation. The representation passes to the closure by compactness. Conversely, strict positivity in these two sectors puts the wedge in the cell.

\subsection{The marked singular pair and its balance}\label{sec:balance}
On one side set $\gamma_j=\sqrt{w_j}$, $G(c)=\ip{\gamma}c$ and $A_{jk}=\gamma_j\gamma_k\operatorname{sgn}(j-k)$. Attach a last marker of conductance $w>0$ to make the skew matrix
\[
 \mathcal A=\begin{pmatrix}A&-\sqrt w\,\gamma\\ \sqrt w\,\gamma^{\mathsf T}&0\end{pmatrix},
 \qquad \sigma=\|\mathcal A\|,\quad K=A/\sigma,\quad \calK=\mathcal A/\sigma .
\]
The positive singular pair values $z$ in descending order satisfy
\[
 \sum_j\arctan(w_j/z)+\arctan(w/z)=(2k-1)\pi/2,\qquad k=1,2,\ldots
\]
Indeed the characteristic polynomial at $iz$ is $i^{N+1}$ times the real part of $(z+iw)\prod_j(z+iw_j)$. This follows by principal minors, since every even sign submatrix in order has Pfaffian of absolute value one by first-row expansion. Angles decrease strictly, so the roots are simple as pairs. At $\sigma/3$ the sum is less than $3\pi/2$ by strict concavity of $\arctan$ on positive arguments. Thus the next pair ratio $\rho$ is below $1/3$, using zero if absent.

\parthead{Orientation and marker mass}
Choose the eigenvector of eigenvalue $-i\sigma$ with real and imaginary parts $(h,0),(sv,t)$ orthonormal and $t>0$. To see positivity, divide coordinate $j$ by its square-root weight, including the marker. The ratio of successive divided entries is
$(1+iw_j/\sigma)/(1-iw_{j+1}/\sigma)$ by subtracting neighboring equations. Thus the arguments increase over a range less than $\pi$, ending at $\pi/2$. It follows that $h>0$ and $h\wedge v$ has positive ordered minors. Here $v$ is unit, $s^2=1-t^2>0$ and $h\perp v$.

Write $a_j=\arctan(w_j/\sigma)$, $x=\sum a_j$, $T=\sum\sin(2a_j)$ and $Y=\sin(2x)$. Then
\[
 \mu=t^2=w\,\partial_w\log\sigma^2=\frac{2Y}{T+Y},\qquad
 \Gamma=\frac w\mu=\frac w2+\frac{\sigma T}{4\sin^2 x},\qquad
 \frac{\sqrt w G(h)}\sigma=t .
\]
The derivative follows by differentiating the simple eigenvalue of $i\mathcal A$. Its log-weight matrix derivative is half the anticommutator with the marker projector. The normalized complex eigenvector has marker mass $t^2/2$. Differentiating the angle sum gives the fraction.

\parthead{Match the two copies}
Both $\mu$ and $\Gamma$ increase strictly with $w$. For $\Gamma$ use $\sigma\sin(2a_j)=2w_j/(1+w_j^2/\sigma^2)$ and decreasing $x$. Also $\sigma^2=\max_{\|c\|=1}(\|Ac\|^2+wG(c)^2)$ by intersecting the top pair with the ordinary space. Convexity gives $\partial_{\log w}\mu\ge\mu(1-\mu)>0$. The angle formula gives limits $0,1$ for $\mu$ as $w$ runs from zero to infinity. Thus there is a unique balance
$\mu_1+\mu_2=1,\ \Gamma_1=\Gamma_2$, since each $\Gamma$ has finite lower endpoint and tends to infinity. The latter limits also follow from $\sigma^2/w\to\|\gamma\|^2$ by the displayed maximum and convexity, which gives $\partial_w\sigma^2\to\|\gamma\|^2$.

\parthead{Why the order covers every positive realization}
If the two blocks interlace, choose alternating labels $i,j,k,l$ in cyclic order, $i,k$ in one block and $j,l$ in the other. Unless both sizes are two, choose a fifth label $e$ in the larger block. Contract $e$ and apply the rank-two Pl\"ucker relation. Its crossing product is $p_{eik}p_{ejl}=0$ and two strictly positive noncrossing products, impossible. Subscripts denote sorted triples. Thus a cyclic rotation suffices. With both sizes two the support is uniform and a consecutive partition always works.

\subsection{Eliminating the common vector}\label{sec:tests}
Use the balanced data, so $s_1=t_2,\ s_2=t_1$. Choose $u$ by taking $c=h_1,d=h_2$ and $X_*=(s_1 v_1,s_2 v_2)$. The sector formula in Section~\ref{sec:lines} gives
\[
 H(p)=G_2(d)\ip{A_1c}{X_1}+G_1(c)\ip{A_2d}{X_2},\qquad
 H_0=H(u)=\sigma_1\sigma_2/\sqrt{\Gamma}.
\]
On either side put
\[
 B=\gamma/G(h)-h,\quad e=(t/s)B,\quad V=vh^{\mathsf T}-hv^{\mathsf T},\quad P=K-sV .
\]
Then $B\perp h,v$, $Kh=sv$, $Kv=-sh+te$, $Ph=0$ and $Pv=te$ by the two marked equations. Allow nonunit lines for calculations, writing $c=a h_1+z_1$, $d=b h_2+z_2$, $z_i\perp h_i$. Write $B_i(z)=\ip{B_i}z$, $u_i=B_i(z_i)$ and $\NN=\|c\|^2\|d\|^2$. Set
\[
 W=((b+u_2)K_1c,(a+u_1)K_2d),\quad J=(bs_1 V_1c,as_2 V_2d).
\]
After normalizing the lines,
$\ell=H(p)/H_0=\ip WX/\sqrt\NN,\ o=\ip pu=\ip JX/\sqrt\NN$.
Both vectors lie in the allowed linear space of $X$ by skew symmetry. For example, the first-sector overlap is
$b s_1(a\ip{v_1}{X_1}-\ip c{v_1}\ip{h_1}{X_1})/\sqrt\NN$
by the two-by-two determinant. The height formula uses $G_i(h_i)=\sigma_i/\sqrt{\Gamma}$.

\parthead{A sufficient linear inequality}
Write $0<\lambda<1$, $C=1-\lambda$, $Z=W-CJ$ and $M=\lambda^2\NN-\|Z\|^2$.
If $M\ge0$ then $\ell\le\lambda+Co$ and
\[
 1-\ell^2-C(1-o^2)
 =(\lambda+Co-\ell)(\lambda+Co+\ell)+\lambda C(1-o)^2\ge0.      \tag{1}
\]
This is strict for $p\ne u$ on the nonnegative closure. With $X=Z/\|Z\|$, the first factor equals $M/[\sqrt\NN(\lambda\sqrt\NN+\|Z\|)]$.

\parthead{The exact squared test}
Let $D=\lambda\NN+C\|J\|^2$. For fixed nonzero lines the squared inequality holds for every unit $X$ in the allowed linear space precisely when
\[
 \boxed{\ \pp=\lambda\NN-\|W\|^2+\frac{C\ip WJ^2}{D}
 =M+\frac{C(D-\ip WJ)^2}{D}\ge0.\ }                           \tag{2}
\]
Indeed $WW^{\mathsf T}\preceq\lambda\NN I+CJJ^{\mathsf T}$ is equivalent by inversion to the first inequality. At equality the only possible unit $X$ with positive height is the normalization of
\[
 W-C\,\ip WJ\,J/D .
\]
We check positivity of its ordered minors when using this test to attain a bound. To see the inversion explicitly, put $T=\lambda\NN I+CJJ^{\mathsf T}$. Then $T^{-1}=(I-CJJ^{\mathsf T}/D)/(\lambda\NN)$ and $T-WW^{\mathsf T}\succeq0$ if and only if $\ip W{T^{-1}W}\le1$. The correction in (2) is fourth order at the center of the line chart. It matters for a finite step.

\subsection{The quadratic, cubic and quartic terms}\label{sec:residuals}
For each positive pair of the marked matrix choose its first axis orthogonal to the marker. Call their span even. Put all the second axes and the kernel, if present, on the odd side. This is an orthogonal splitting with the marker odd and $\calK$ exchanging sides. In particular $\gamma$ is even by applying $\calK$ to the marker. Restrict to ordinary coordinates, excluding $h$ from the even part. Call the remaining spaces $E,O$. Thus $B\in E$, $v\in O$ and $P$ exchanges the two. With equal ordinary weights this splitting can be taken as reversal parity.

For a residual $z$ on side $i$ suppress its index, set $\xi=\ip zv$, and define
\[
 \begin{aligned}
 R(z)&=\lambda^2(\|z\|^2-s^2\xi^2)-\|Pz\|^2-t^2 B(z)^2,\\
 D_i(z)&=\lambda s^2\xi^2+\|Pz\|^2-s^2 B(z)^2,\qquad
 L_i(z)=s^2\xi^2+\|Pz\|^2 .
 \end{aligned}
\]
Use $R_i$ for the first form. All three forms split by parity. Expanding Section~\ref{sec:tests} gives
\[
 \begin{aligned}
 M_2&=b^2R_1(z_1)+a^2R_2(z_2)+2(1+\lambda)ab\,u_1 u_2,\\
 M_3&=-2bD_1(z_1)u_2-2aD_2(z_2)u_1,\\
 M_4&=\lambda^2\|z_1\|^2\|z_2\|^2-L_1(z_1)u_2^2-L_2(z_2)u_1^2,\\
 M&=M_2+M_3+M_4 .
 \end{aligned}                                                     \tag{3}
\]
For example the first component of $Z$ is $(\lambda b+u_2)s_1V_1c+(b+u_2)P_1 z_1$. Use $\ip{v_1}{P_1 z_1}=-t_1 e_1(z_1)$ and $s_1=t_2$. The coefficient $-s_1^2 u_1^2$ in $D_1$ arises from the second component.

\parthead{Spectral controls on the two spaces}
Let $r_i=\rho_i^2$, $\beta_i=\|B_i\|^2$. On $E$ define
\[
 U=P^{\mathsf T}P+t^2 BB^{\mathsf T},\quad
 R=\lambda^2 I-U,\quad D_i=U-BB^{\mathsf T},\qquad 0\preceq U\preceq r_i I .
\]
Indeed $\ip z{Uz}=\|\calK(z,0)\|^2$ and $(z,0)$ is orthogonal to the top pair. On $O$ let $T_o$ scale $v$ by $t$ and fix its perpendicular. Rescaling $Pz$ for $z\in E$ by $T_o^{-1}$ adds $s^2e(z)^2=t^2 B(z)^2$ to its squared norm. Thus $U=(PT_o^{-1})(PT_o^{-1})^{\mathsf T}$ on $E$ and
\[
 \|PT_o^{-1}\|_{O\to E}\le\rho,\qquad R|_O\succeq(\lambda^2-r_i)T_o^2 .
\]
The quadratic test for all tangents is $M_2\ge0$ at $a=b=1$. Indeed maximize $\ell-Co$ over $X$ by $Z/\|Z\|$. This varies smoothly near $u$ inside the cell. In (1) the last term is fourth order. All line variations are allowed, and the pure lines are smooth functions of the plane near $u$ by constant rank.

In particular a null line variation gives the sharp tangent ratio if its first-order wedge derivative is nonzero. For an arbitrary differentiable unit-wedge curve through $u$, $1-o^2=\|p-ou\|^2$ has quadratic coefficient $\|p'(0)\|^2$. The optimized $X$ gives the smallest quadratic residual for each choice of line derivatives, by (1) and the identity for its first factor. Varying only $X$ gives ratio one.

\section{A weight-independent inequality}\label{sec:allweights}

\subsection{Uniform estimates for a marker}\label{sec:marker}
The needed bounds, valid for every side and every positive marker, are
\[
 \beta=\|B\|^2<B_0=.235,\qquad \|e\|^2<E_0=.0492 .               \tag{4}
\]
Using Section~\ref{sec:balance} and $w=\sigma\cot x$, let $V_0=\sum\tan a_j$. Then
\[
 1+\beta=\frac{(T+Y)V_0}{4\sin^2 x},\qquad \|e\|^2=\frac{2Y}{T-Y}\,\beta .
\]
Here $T>Y$ by strict subadditivity of sine on positive arguments of sum less than $\pi$. Hold $x$ fixed. After clearing denominators, each upper bound asks for an upper estimate on
$(T+Y)V_0-k(T-Y)$, with $k=0$ or $2E_0\sin^2 x/Y$. Allow zero angles on this compact simplex. Vary two positive angles of sum $p$ and put $q=\tan a+\tan b$. Their sine sum is $4\sin^2 p/q-\sin(2p)$. Thus the expression is a constant plus
\[
 [T_{\rm rest}+Y-\sin(2p)]q+4\sin^2 p\,(V_{\rm rest}-k)/q .
\]
The bracket is nonnegative by subadditivity on the remaining angles and the marker, strictly positive if any ordinary angle remains. The expression is convex or increasing in $q$. Its maximum occurs at equal angles or a zero angle. For $k>0$ an unequal positive pair is strictly suboptimal, since the expression is strictly convex or strictly increasing. For $k=0$ choose a maximizer with fewest positive entries. Thus it suffices to check equal positive angles. A singleton gives $\beta=0$ and satisfies both cleared bounds.

\parthead{Compare equal angles with a continuous interval}
For $N\ge2$ equal positive angles write $y=x/N$, $S(u)=\sin u/u$, $d=S(2x)$ and $f=S(2y)$. Direct substitution gives
\[
 1+\beta_N=\frac{S(y)^2+d\tan y/y}{2S(x)^2},\quad
 1+\beta_\infty=\frac{1+d}{2S(x)^2},\qquad \|e_N\|^2=\frac{2d\beta_N}{f-d}.
\]
Since $S(y)^2\le(1+f)/2$ by cosine variance and $f\tan y/y=S(y)^2$,
\[
 2S(x)^2(\beta_\infty-\beta_N)\ge (1-f)(1-d/f)/2\ge (1-f)(1-\cos x)/2 .
\]
Here $f\ge S(x)$. The ratio $1+\beta_\infty$ of second moment to squared mean of $\cos(xu)$ on $[0,1]$ increases to $\pi^2/8$. Its log derivative is twice the difference of the means of $-u\tan(xu)$ under weights $\cos^2(xu)$ and $\cos(xu)$. Both the extra weight and the integrand decrease, so this difference is nonnegative.

Finally $1+d-2S(x)^2$ is twice this cosine variance, at most $2x^4/45$ since $\cos z$ is $1/2$-Lipschitz in $z^2$. Integrating $1-\cos(2xu)\ge8x^2u^2/\pi^2$ gives
\[
 \frac{1+d-2S(x)^2}{1-d}\le\frac{\pi^2 x^2}{60}\le\frac{1-\cos x}{2}.
\]
For the last step use $\sin(x/2)\ge\sqrt2 x/\pi$. Hence $\beta_N/(f-d)\le\beta_\infty/(1-d)$. The scalar check in Section~\ref{sec:weighted} finishes (4).

\subsection{Completing the squares}\label{sec:weighted}
To see $2d\beta_\infty/(1-d)<E_0$, put $u=x^2\le5/2$ and use alternating Taylor bounds
\[
 S(x)\ge A=\sum_{i=0}^5\frac{(-u)^i}{(2i+1)!}>0,\qquad
 d\le D_0=\sum_{i=0}^6\frac{(-4u)^i}{(2i+1)!}\le1 .
\]
The numerator $1+d-2S(x)^2$ is nonnegative. It suffices to check positivity of
\[
 p(u)=[E_0(1-D_0)A^2-D_0(1+D_0-2A^2)]/u.
\]
Every coefficient of $(1+z)^{15}p(\tfrac58(j+z/(1+z)))$ exceeds $1/10000$ for $j=0,1,2,3$ by rational expansion. This covers the interval including its endpoints. The script \texttt{weighted\_check.py} gives the four minima.

\parthead{Complete the even and odd squares separately}
Take $\lambda=.45$, $r=1/9$. On both even parts, $\sqrt{\beta_1\beta_2}=\|e_1\|\|e_2\|\le E_0$ by balance. Thus $M_2$ controls $b^2\|z_1\|^2+a^2\|z_2\|^2$ with coefficient $\delta=\lambda^2-r-(1+\lambda)E_0>.02$. Complete the squares in $b z_1,a z_2$ against $M_3$. The amount spent from $\lambda^2\|z_1\|^2\|z_2\|^2$ for this and the negative quartics, per unit norm product, is at most
\[
 r(\beta_1+\beta_2)+\frac{\beta_2\|D_1\|^2+\beta_1\|D_2\|^2}{\delta}
 \le r(B_0+E_0^2/B_0)+B_0(r^2+E_0^2)/\delta<.201 .
\]
Indeed order $\beta_1\ge\beta_2$. Their sum has the indicated bound by the product constraint. Since $\|D_i\|\le\max(r,\beta_i)$ and $\beta_2\le E_0$, the numerator is at most $2r^3$ if $\beta_1\le r$, and at most $\beta_1(r^2+E_0^2)$ otherwise.

For an odd part on side $i$ with an even part on $j$, put $z=s_i^2$, $t=\sqrt{1-z}$. By Section~\ref{sec:residuals}, $\|T_o^{-1}D_i\|\le\lambda z/t+r$ and $\|L_i\|\le z+r$. Completing the corresponding odd square and adding the negative quartic costs at most
\[
 \beta_j\left[z+r+\frac{(\lambda z/t+r)^2}{\lambda^2-r}\right]
 \le\min\{B_0,E_0(1-z)/z\}\left[z+r+\frac{(\lambda z+r)^2}{(1-z)(\lambda^2-r)}\right]<.178 .
\]
The right bound increases to the switch $E_0/(E_0+B_0)$ and is convex thereafter, with both endpoint values below $.178$. Odd--odd uses only a positive quartic. More explicitly, with $v$ the odd part on side one, the terms used for its square are $b^2R_1(v)-2bD_1(v)u_2$. They are bounded below by $-u_2^2\ip{D_1v}{R_1^{-1}D_1v}$. The other odd part has its own square. The four products add up to the full squared norm product. Since $\lambda^2=.2025$, this proves $M\ge0$.
\highlight{For all positive weights, $\ell\le.45+.55o$, hence $C_*\ge11/20$ by (1).\\
This also proves $F=H_0^2$ and uniqueness of $u$.}
There is no lower cutoff on masses or weights. The bound survives every positive degenerating sequence as a liminf, with the optimizer taken at its own weights.

The estimate extends by continuity to nonnegative conductances whenever some basis retains positive weight. Indeed $F$ stays positive, and any cluster point of the optimizers on the compact closure maximizes the limiting height. Passing the inequality to the limit with that point gives uniqueness. If every basis weight vanishes then $F=0$ and the normalized ratio is undefined.

This gives the uniqueness in Theorem~\ref{thm:weights} and the bound
$11/20$. Section~\ref{sec:sharp} replaces $11/20$ by the sharp constant.
The calculations here use strict quadratic coercivity at $\lambda=.45$.
For sharp coefficients we must allow a null direction of the quadratic
form and keep track of the two higher degrees separately.

\section{All finite tangents at unit weights}\label{sec:tangents}
\subsection{The balanced trigonometric frame}\label{sec:unit}
From now through Section~\ref{sec:computations} all ordinary conductances
are one. On a side with $N$ ordinary labels let $x$ be their total angle
from Section~\ref{sec:balance}. To distinguish a trigonometric ratio from
the denominator $D$ of (2), write
\[
 \alpha=x/N,\quad \sigma=\cot\alpha,\quad w=\sigma\cot x,\quad
 d_N(x)=\frac{\sin(2x)}{N\sin(2\alpha)},\quad
 \mu=\mu_N(x)=\frac{2d_N(x)}{1+d_N(x)}.
\]
The marker conductance is $w$. We keep $t^2=\mu$, $s^2=1-\mu$ and
\[
 \Gamma=\frac{w}{\mu}=\frac{N\cos^2\alpha}{2\sin^2 x}(1+d_N(x)).
\]
The vectors $h,v$ are the normalized cosine and sine vectors at
$\theta_j=(2j-N-1)\alpha$. Their unnormalized squared norms are
$N(1+d_N)/2$ and $N(1-d_N)/2$. Indeed the successive phases have
constant difference $2\alpha$ and the marker ends at phase $\pi/2$.
Summing geometric series gives $K\cos\theta=\sin\theta$ and
$K\sin\theta=(\cos x/\cos\alpha)\bfone-\cos\theta$. These formulas
also give $G(\cos\theta)=\sin x/\sin\alpha$.
The even and odd spaces are the reversal eigenspaces, excluding $h$
from the even one.

\subsection{A variation through the marker}\label{sec:twomode}
Assume $N_i\ge3$. On each side take a unit even axis $z_i$ of the second
marked pair. It is the cosine vector just described, with $\alpha_i$
replaced by $\beta_i'$ satisfying
\[
 \pi<N_i\beta_i'<3\pi/2,\qquad
 N_i\beta_i'+\arctan(w_i\tan\beta_i')=3\pi/2 .
\]
In this paragraph $w_i$ is the marker weight on side $i$.
The second pair is orthogonal to the top pair. Put $y_i=N_i\beta_i'$,
\[
 \rho_i=\frac{\cot\beta_i'}{\cot\alpha_i},\qquad
 \nu_i=\frac{2d_{N_i}(y_i)}{1+d_{N_i}(y_i)},\qquad
 p_i=\rho_i\sqrt{\nu_i}/s_i .
\]
Here $\nu_i$ is the squared marker projection of the second pair by the
same eigenvalue derivative as for the first. The marker coordinate of
$\calK_i(z_i,0)$ has absolute value $\rho_i\sqrt{\nu_i}$.
Choose the sign giving $e_i(z_i)=p_i$, where $e_i(z)=\ip{e_i}z$.
Since $t_1=s_2$ and $t_2=s_1$, we have
$B_1(z_1)B_2(z_2)=p_1p_2$. Each $p_i<\sqrt{E_0}$ by (4).

Take $c=h_1+\epsilon U z_1$ and $d=h_2-\epsilon V z_2$ and normalize
the lines. Choose $X=Z/\|Z\|$ at each step for the value of $\lambda$
specified below. Before normalization the quadratic term in (3)
divided by $\epsilon^2$ is
\[
 (\lambda^2-\rho_1^2)U^2+(\lambda^2-\rho_2^2)V^2
             -2(1+\lambda)p_1p_2 UV .
\]
The last term isolates the contribution of the shared marker. It
vanishes if either marker response vanishes. Define $\lambda_g$ as
the unique root above $\max_i\rho_i$ of
\begin{equation*}
 (\lambda_g^2-\rho_1^2)(\lambda_g^2-\rho_2^2)
       =(1+\lambda_g)^2p_1^2p_2^2. \tag{A}\label{eq:slice}
\end{equation*}
Each factor $(\lambda^2-\rho_i^2)/(1+\lambda)$ is increasing there
and at $.45$ exceeds $E_0$ since $\rho_i<1/3$.
Take $\lambda=\lambda_g$, $U=1$ and
$V=(\lambda_g^2-\rho_1^2)/[(1+\lambda_g)p_1p_2]$.
The quadratic form vanishes and Section~\ref{sec:residuals} gives the
limiting ratio $1-\lambda_g$. This is the best tangent on the chosen
two-line slice, allowing all motions of the common vector.
For $N_i=2$ the even residual space is zero there. Use
$\rho_i=p_i=0$ and vary the other side alone, giving ratio
$1-\max_i\rho_i$. If both counts are two, $F=4$ and the two losses
agree identically.

\subsection{The full tangent equation}\label{sec:finiteg}
Suppose $N_1,N_2\ge3$. On each even residual space define
\[
 g_i(\lambda)=\ip{B_i}{(\lambda^2 I-U_i)^{-1}B_i},
 \qquad \lambda>\rho_{\max}=\max_i\rho_i .
\]
The odd forms of $M_2$ are then positive by Section~\ref{sec:residuals}.
Rescale the even variables by the positive square roots of
$\lambda^2I-U_i$. The remaining coupling has rank one, so nonnegativity
is equivalent to $(1+\lambda)^2g_1g_2\le1$.
\begin{proposition}\label{prop:tangent}
The best tangent ratio is $1-\lambda_T$ where
\[
 (1+\lambda_T)^2g_1(\lambda_T)g_2(\lambda_T)=1,\qquad
 \rho_{\max}<\lambda_T<.45 .
\]
\end{proposition}
\begin{proof}
Each $(1+\lambda)g_i$ decreases strictly, by expansion in an eigenbasis.
At the left endpoint at least one factor diverges by the second marker
projection. The product is less than one at $.45$ by the strict even
estimate of Section~\ref{sec:weighted}. Write
$r_i'=(\lambda_T^2 I-U_i)^{-1}B_i/\sqrt{g_i(\lambda_T)}$.
Normalize $h_1+\epsilon r_1',h_2-\epsilon r_2'$ and take $X=Z/\|Z\|$
at $\lambda_T$. This makes $M_2=0$ and moves a line to first order.
The conclusion follows from the tangent comparison in
Section~\ref{sec:residuals}.
\end{proof}

\parthead{A scalar formula}
On one side put $z=\lambda\sigma$ and $\Theta=N\arctan(1/z)$. Then
\begin{equation*}
 g(\lambda)=\frac{w\sin\Theta}{\mu(z\cos\Theta-w\sin\Theta)}
                      +\frac1{1-\lambda^2} .\tag{B}\label{eq:finiteg}
\end{equation*}
Indeed each positive singular pair has one even axis and one axis in
the odd space enlarged by the marker. Write $q_j$ for its squared
singular value and $\nu_j=w\,\partial_w\log q_j$ for its marker mass.
Its normalized even axis for $j\ge2$ has squared $B$ component
$q_j\nu_j/(\sigma^2\mu)$ by the marker entry calculation.
Thus $\mu g$ sums $q_j\nu_j/(z^2-q_j)$ over $j\ge2$. Zero modes contribute
zero. Including $j=1$ gives minus the log-marker derivative of the log
absolute characteristic polynomial at fixed $\mathrm i z$.
The angle formula of Section~\ref{sec:balance} yields the trigonometric
fraction before division by $\mu$. Removing the top term gives
\eqref{eq:finiteg}. Retaining only $j=2$ on each side gives
\eqref{eq:slice}, since the two factors $t_i/s_i$ cancel in the product.

\section{A sharp symmetric cut}\label{sec:symmetric}
\subsection{The quartic equation}\label{sec:quartic}
Now $N_1=N_2=5$, $s=t=1/\sqrt2$, $e=B$, and the two sides are identical. Set $\alpha=x/5$. The balance equation $d_5(x)=1/3$ gives
\[
 \zeta=\cos(2\alpha)=\sqrt{(9+\sqrt{105})/24},
 \quad \sigma^2=(1+\zeta)/(1-\zeta).
\]
Indeed $3\sin(10\alpha)=5\sin(2\alpha)$ gives $24\zeta^4-18\zeta^2-1=0$. Use the common frame in Section~\ref{sec:unit} and put
\[
 T=\sqrt2 P,\quad d_0=\tfrac12\mathrm{tr}(T^{\mathsf T}T),\quad
 b_0=\|B\|^2,\qquad q_0=\|TB\|^2 .
\]
In this section $r,y$ denote the two residuals $z_1,z_2$. The map $T$ reverses parity, kills $h$, and sends $v$ to $B$.
Write $E$ for the even subspace perpendicular to $h$ and $O$ for the odd subspace, both two-dimensional. The restrictions $U_E,U_O$ of $T^{\mathsf T}T$ have the same eigenvalues, since the two blocks of $T$ are negative transposes. They have trace $d_0$ and determinant $p_0=(d_0^2-\tfrac12\mathrm{tr}((T^{\mathsf T}T)^2))/2$.

\parthead{The unique critical root}
On the even part of $2M_2$, the sum and difference variables $b r\pm a y$ have matrices, each with prefactor $1/2$,
\[
 R_+=2\lambda^2 I-U_E+(1+2\lambda)BB^{\mathsf T},\qquad
 R_-=2\lambda^2 I-U_E-(3+2\lambda)BB^{\mathsf T}.
\]
The odd part is separate on each side with matrix $R_o=2\lambda^2 I-U_O-\lambda^2 vv^{\mathsf T}$. The determinant of $R_-$ gives the promised exact number.
\highlight{$\lambda_*$ is the root in $(.35126980406,.35126980407)$ of
\[
 4\lambda^4-2\lambda^2[d_0+(3+2\lambda)b_0]+p_0+(3+2\lambda)(d_0 b_0-q_0)=0 .
\]}
For reproducibility the following rational bounds suffice. The polynomial is negative then positive at the displayed endpoints. We have
\[
 .10238<d_0<.10239,\quad .000633<p_0<.000634,\quad .04225<b_0<.04226 .
\]
One can check the signs with rational arithmetic by enclosing $\zeta$ between $.89552011809616$ and $.89552011809618$ using $24\zeta^4-18\zeta^2-1=0$. For $j>i$ use
\[
 T_{ji}=\sqrt{2(1-\zeta^2)}\left[\frac1{1+\zeta}-\frac3{10}
 \frac{\sin(2(j-i)\alpha)}{\sin(2\alpha)}\right],
\]
where the ratios start at $1,2\zeta$ and satisfy the recurrence $u_{j+1}=2\zeta u_j-u_{j-1}$. The unnormalized cosine vector is $(2\zeta^2-1,\zeta,1,\zeta,2\zeta^2-1)$ with squared norm $10/3$. Exact calculations appear in \texttt{gluing\_check.py}. The following bounds identify the vanishing eigenvalue.

\subsection{An extremal direction}\label{sec:optimaldir}
The common largest eigenvalue of $U_E,U_O$ is below $.096$ by their trace and determinant. The largest eigenvalue of $U_O+.352^2vv^{\mathsf T}$ is below $.186$. Indeed its trace is $d_0+.352^2$ and its determinant is $p_0+.352^2(d_0-b_0)$, using $\|Tv\|^2=b_0$. In each case the stated upper endpoint exceeds half the trace and gives a positive characteristic polynomial.

For $.351<\lambda<.352$ it follows that
\[
 R_o\succ .060 I,\qquad R_+\succ .150 I,\qquad
 \operatorname{tr}R_->0,\quad R_-'=4\lambda I-2BB^{\mathsf T}\succ0 .
\]
Thus $R_-$ reaches positive semidefiniteness exactly at the specified root. The sign change there is unique. In particular $M_2$ is nonnegative and has a one-dimensional kernel on the residuals when $a=b=1$.

\parthead{The optimizing variation}
Take a unit $z$ in that kernel on the difference side, equivalently
\[
 z\ \propto\ (2\lambda_*^2 I-U_E)^{-1}B,\qquad
 c=\frac{h+\epsilon z}{\sqrt{1+\epsilon^2}},\qquad
 d=\frac{h-\epsilon z}{\sqrt{1+\epsilon^2}},\qquad
 X=\frac{Z}{\|Z\|}.
\]
Here $Z=W-(1-\lambda_*)J$. The inverse exists by the bound on $U_E$. The frame of Section~\ref{sec:lines} now gives an explicit interior competitor for all sufficiently small $\epsilon$. The quadratic term vanishes. The cubic term in (3) vanishes too, by the opposite signs and equal norms. As $M=O(\epsilon^4)$, Section~\ref{sec:tests} gives
\[
 1-\ell^2-(1-\lambda_*)(1-o^2)=O(\epsilon^4).
\]
This is a genuine tangent. In fact $J$ has norm $1/(1+\epsilon^2)$ here since $z$ is even, so $1-o^2\ge 1-(1+\epsilon^2)^{-2}$. The limit of the deficit ratio is $1-\lambda_*$. Together with Section~\ref{sec:residuals} this minimizes the ratio over \emph{all} nonzero tangents, including odd directions and motion of the third vector.

\subsection{From tangent to global}\label{sec:symglobal}
Take $\lambda=\lambda_*$. Decompose the residuals in (3) by reversal parity. All single-side quadratic forms split by parity, and $B$ kills the odd part. We show $2M\ge0$ by completing squares, retaining the entire null direction in $R_-$.

\parthead{Even residuals}
Write $r,y$ temporarily for the even parts. In this paragraph set $D=U_E-BB^{\mathsf T}$, so $2D_i(r)=r^{\mathsf T}Dr$. Since $Tv=B$, the projection of $Tr$ on $v$ has square $B(r)^2$. Thus $0\preceq D\preceq .096 I$. Define
\[
 L(r,y)=(Dr)B(y)+(Dy)B(r)-B\ip r{Dy}.
\]
It is symmetric, with $\ip rL=\ip r{Dr}B(y)$ and $\ip yL=\ip y{Dy}B(r)$. The even contribution to $2M_3$ is therefore $-2\ip{b r+a y}L$. It couples only to the sum variable. Completing its square with $\tfrac12 R_+$ costs at most
\[
 2\ip L{R_+^{-1}L}\le
 \frac{18(.096)^2 b_0}{.150}\|r\|^2\|y\|^2 .
\]
The difference term stays nonnegative. The negative terms of $2M_4$ cost at most $2(.096)b_0$ times the same norm product. Together the two costs are less than $.056\|r\|^2\|y\|^2$, covered by the available coefficient $2\lambda^2>.246$.

\parthead{One odd and one even residual}
Write $r$ for the odd part of the first residual and $y$ for the even part of the second. On the odd side $2D_1$ has matrix $D_o=\lambda vv^{\mathsf T}+U_O$ of norm less than $.448$. Complete the square in $b r$ against $R_o$ for its cubic term $-2\ip{b r}{D_o r}B(y)$. The cost is at most $.448^2 b_0/.060$ times $\|r\|^2\|y\|^2$. The negative quartic term costs at most $1.096 b_0$ times that product. Thus
\[
 b_0(1.096+.448^2/.060)<.192<2\lambda^2 .
\]
The reversed parity choice uses the separate square in $a y$. For two odd residuals only the positive quartic product remains. Each square has been used once and the four norm products sum to the full product. This gives the global bound.

\highlight{Throughout the positive closure,
$\displaystyle H(p)/H_0\le \lambda_*+(1-\lambda_*)\ip pu$.
The squared-score coefficient $1-\lambda_*$ is sharp.}
By (1) the squared inequality is strict off $u$. Compactness then
forces any minimizing sequence to approach $u$.

\subsection{Comparison with the two-pair rotation}\label{sec:oldrotation}
The two-mode calculation \eqref{eq:slice} gives $.650543941\ldots$
here. A different variation, used in \cite{stability}, rotates both
members of the top singular pair. To compare these two variations
directly, use $\ell_2$ for twice the second marker mass.
For $N=5$ the squared singular pair values of the unscaled marked matrix solve
\[
 g(z)=z^3-(10+5w)z^2+(5+10w)z-w=0.
\]
Write $N,P,J$ locally for the three scalar quantities below. The top root is $z_1=\sigma^2$. The next root $z_2$ is in $(1.2271,1.2273)$ since $1.8909<w<1.891$ and the signs at zero and the endpoints are $-,+,-$. The marker mass on that pair is $wz_2'(w)/z_2$, by differentiating the Hermitian eigenvalue of $i\sigma\mathcal K$ under marker scaling. Indeed the log-weight derivative of that matrix is half its anticommutator with the marker projector. The marker mass of the real pair is twice that of a unit complex eigenvector. Substitution gives $\rho=\sqrt{z_2/z_1}<.261$ and $\ell_2=2wz_2'(w)/z_2<.60$.

For this rotation take the two top oriented pairs on each marked child, with marker projections along their second vectors. Add $\epsilon$ times the second pair to the first on one side and $-\epsilon$ times it on the other. Multiply coordinates with opposite marker usage and normalize. With $r=\epsilon^2$ the squared norm, height and overlap, each relative to its unnormalized value at zero, are
\[
 \begin{gathered}N=(1+r)^2[1+(2+4\ell_2)r+\ell_2(2-\ell_2)r^2],
 \\ P=1+[2\rho+(1+\rho)^2\ell_2]r+\rho^2\ell_2(2-\ell_2)r^2,\quad J=1+\ell_2 r .\end{gathered}
\]
Indeed the marker-used parts of these three child quantities are $(1+r)(1+\sqrt{\ell_2}\epsilon)^2/2$, $(1+\sqrt{\ell_2}\epsilon)(1+\rho\sqrt{\ell_2}\epsilon)/2$, $(1+\sqrt{\ell_2}\epsilon)/2$, with totals $(1+r)^2,1+\rho r,1$. The rotation ratio is $(N-P^2)/(N-J^2)$.
Taking $r\downarrow0$ gives
\[
 1-\rho\frac{2+(2+\rho)\ell_2}{2+\ell_2}=.6646002265\ldots .
\]
The ratio at $\epsilon=10^{-4}$ is also above $.66$ by the same
rational brackets. Both exceed the two-mode value, which in turn
exceeds $1-\lambda_*=.6487301959349\ldots$.

\section{The asymmetric seven-label cut}\label{sec:unequal}
For $m=4,n=5$ the even residual space of each side is one-dimensional.
The resulting two-variable problem exhibits a cubic term missing in the
symmetric calculation. We first eliminate odd components, then locate
every possible improvement in one rectangle. A strictly convex
polynomial on that rectangle determines the coefficient and the plane.

\subsection{Three ordinary labels against four}\label{sec:seven}
Now the external conductances are one and $(N_1,N_2)=(3,4)$. The following algebraic recipe specifies the data without transcendental inputs. For each $N$ let $q=\sigma^2$ and $A_N=\binom N2$, $B_N'=\binom N3$, $C_N=\binom N4$. By the characteristic polynomial in Section~\ref{sec:balance},
\[
 w=\frac{q^2-A_N q+C_N}{Nq-B_N'},\qquad
 \Gamma=q\frac{\dd w}{\dd q}=\frac{q(2q-A_N-Nw)}{Nq-B_N'} .
\]
Use the larger squared pair root and the common $\Gamma$ with $w_1+w_2=\Gamma$. Then $\mu_i=w_i/\Gamma$, $\beta_i=N_i\Gamma/q_i-1$ and $r_i=(A_{N_i}+N_iw_i)/q_i-1$.
The balance has $\Gamma=2.4788186581210\ldots$ and $\mu_1=.6062846439015\ldots$.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$N_i$ & $q_i$ & $\beta_i$ & $r_i$ & $d_i=r_i-\beta_i$\\
\midrule
3 & 7.30281588 & .01829980 & .02817998 & $+.00988017$\\
4 & 9.38106235 & .05694582 & .05572221 & $-.00122361$\\
\bottomrule
\end{tabular}
\end{center}
The entries are rounded. Put $\eta_i=\sqrt{\beta_i}$, $f_i=r_i-\mu_i\beta_i$. Each $E_i$ is a line spanned by $B_i/\eta_i$ and $U_i=r_i$ there. Thus on the even parts $D_i=d_i$ and $L_i=f_i$. The optimal tangent coefficient is $1-\lambda_T$ with
\[
 (\lambda_T^2-r_1)(\lambda_T^2-r_2)=(1+\lambda_T)^2\beta_1\beta_2,
 \quad \lambda_T>\max_i\rho_i,\qquad \lambda_T=.29309932640943\ldots
\]
by the two-by-two determinant of $M_2$. Each $(\lambda^2-r_i)/(1+\lambda)$ increases here and the odd part is positive. A null direction is given in Section~\ref{sec:localize}.

\parthead{Eliminate the odd parts of the linear test}
On the odd space use first axis $v_i$. The matrix $P_i^{\mathsf T}P_i=qq^{\mathsf T}$ there has rank one and trace $f_i$, since $P_i$ exchanges the parities. Its first diagonal entry is $\mu_i^2\beta_i/(1-\mu_i)$ from $Pv=te$. Use nonnegative square roots of this entry and the remaining trace as the two components of $q$, padding by a zero axis for $N_1=3$. Write $V_0=\diag(1-\mu_i,0)$ and
\[
 R_o=\lambda^2(I-V_0)-qq^{\mathsf T},\quad D_o=\lambda V_0+qq^{\mathsf T},\quad
 S_o=\lambda^2 I-\beta_j(V_0+qq^{\mathsf T}+D_oR_o^{-1}D_o).
\]
For $\lambda_T\le\lambda\le .29311200349059221048088844611558$, on each side,
\[
 (R_o)_{11}>.019,\quad \det R_o>.001,\quad (S_o)_{11}>.027,\quad \det S_o>.002.
\]
These rational interval signs complete the odd squares exactly as in Section~\ref{sec:weighted}. Thus $M$ is at least its purely even value, strictly so if $ab\ne0$ and an odd residual is present. In detail the completed square leaves at least
$\|z_{j,\rm even}\|^2\ip{z_{i,\rm odd}}{S_o z_{i,\rm odd}}$ for each mixed term. If the even factor vanishes, the original positive odd square remains.

\textbf{Bracketing the data.} Set
\[
 \Gamma_- = 2.4788186581210157460688365395443152472227,\qquad \Gamma_+=\Gamma_-+10^{-40}.
\]
The expression $w_1+w_2-\Gamma$ is negative at the lower endpoint and positive at the upper endpoint. Inverting the displayed increasing functions by rational bisection in $(7,8)$ and $(9,10)$ suffices. The checker encloses square roots by integer square roots and rounds outwards throughout.

\subsection{Localization of a possible improvement}\label{sec:localize}
Write $x,y$ for the even coordinates on $B_i/\eta_i$. In the rest of this section let
\[
 \lambda_- = .29311200349059221048088844611557,\qquad
 \lambda_+ = \lambda_-+10^{-32},\qquad \lambda\in[\lambda_-,\lambda_+] .
\]
Put $A_i=\lambda^2-r_i$, $\eta=\eta_1\eta_2$ and $k=\lambda^2-f_1\beta_2-f_2\beta_1>.084$.
By (3) the even value is
\[
 M_e=A_1 b^2x^2+A_2 a^2y^2+2(1+\lambda)\eta abxy
      -2xy(bd_1\eta_2x+ad_2\eta_1y)+kx^2y^2.
\]
For $ab=0$ it is nonnegative by $k A_i>d_i^2\beta_j$. Otherwise rescale both lines to $a=b=1$. With $xy\ge0$ the two cubic summands have opposite signs or vanish, so the same estimates give $M_e\ge0$. By (1), a nontrivial equality or a violation needs $M_e<0$.

\parthead{The cubic obstruction and a small rectangle}
Set $y=-\tau x$, $\tau>0$. Then $M_e=x^2 Q$ with
\[
 Q=A_1+A_2\tau^2-2(1+\lambda)\eta\tau+
 2x\tau(d_1\eta_2-d_2\eta_1\tau)+k\tau^2 x^2 .
\]
At $\lambda_T$ the choice $\tau=\tau_0=(1+\lambda_T)\eta/(\lambda_T^2-r_2)$ kills the constant in $Q$. The coefficient of $x$ is positive since $d_1>0>d_2$. The choice $X=Z/\|Z\|$ therefore beats the tangent ratio for small negative $x$ by (1). Indeed $1-o^2$ has exact order $x^2$ since $\|J\|=1$ before line normalization, and the correction in (1) has order four.

Return to the stated $\lambda$ interval. With $\tau_0=(1+\lambda)\eta/A_2$ the constant is at least $A_2(\tau-\tau_0)^2$. Minimizing over $x$ shows $Q<0$ requires
\[
 \sqrt{kA_2}\,|\tau-\tau_0|<d_1\eta_2-d_2\eta_1\tau,\qquad
 0<-x<2(d_1\eta_2/\tau-d_2\eta_1)/k.
\]
Substitution gives $1.32<\tau<1.45$, $-.05<x<0$.

\parthead{The squared correction cannot help an odd component}
Write $D_e=1+\lambda x^2 n$, $n=1+\tau^2+\tau^2x^2$, $E=\lambda n-\eta\tau$. Then $(D-\ip WJ)_e=x^2 E\in[0,.003]$ and $E>.7$. For odd residuals of squared norms $u,v$ and squared $v_i$-components $j_1,j_2$, $\|J\|^2=1+s_1^2 j_1+s_2^2 j_2$ and
\[
 \ip WJ=1-\eta xy+s_1^2 j_1(1+\eta_2 y)+s_2^2 j_2(1+\eta_1 x).
\]
The denominator increases by
\[
 \Delta D=\lambda[(1+y^2)u+(1+x^2)v+uv]+C(s_1^2 j_1+s_2^2 j_2).
\]
Since $0\le j_1\le u,\ 0\le j_2\le v$, the increase of $D-\ip WJ$ is at least $.1(u+v)+\lambda uv$. For instance $\lambda(1+y^2)-s_1^2(\lambda+\eta_2 y)>.1$. The increase $\Delta D$ is at most $u+v+\lambda uv$. Thus $D-\ip WJ\ge x^2 E(1+\Delta D/(2D_e))$. Squaring shows the correction in (2) cannot decrease.

\subsection{The algebraic root and the equality plane}\label{sec:algebraic}
It remains to check only even variables. The polynomial governing (2) is
\[
 \Phi(x,\tau,\lambda)=Q(1+\lambda x^2 n)+(1-\lambda)x^2(\lambda n-\eta\tau)^2 .
\]
Indeed $\pp_e=x^2\Phi/D_e$. If $\Phi\le0$ with $x\ne0$ on the preceding rectangle then
\[
 -x\le\frac{2\tau(d_1\eta_2-d_2\eta_1\tau)}
 {k\tau^2+(1-\lambda)E^2/D_e}<.017 .
\]
Use $\mathcal B=[-.017,0]\times[1.32,1.45]$ and the $\lambda$ interval in Section~\ref{sec:localize}.
\highlight{There is exactly one solution in this box of
\[
 \Phi=\partial_x\Phi=\partial_\tau\Phi=0 .
\]
The sharp coefficient is $1-\lambda$ at this solution. The coefficient lies strictly between
$.70688799650940778951911155388442$ and $.70688799650940778951911155388443$.}

\parthead{A rational certificate for the minimum}
On the entire box, $\partial_\lambda\Phi>1.51$, $\Phi_{xx}>1.08$, $|\Phi_{x\tau}|<.038$ and $\Phi_{\tau\tau}>.0603$. In particular $\nabla^2_{x,\tau}\Phi\succ .04 I$. Let
\[
 P_0=(-.00573509470863877712864646656865457,\quad
 1.38250903857722520451166042378080828).
\]
The gradient norm at $P_0$ is below $.04\cdot10^{-27}$ uniformly in $\lambda$. By strong convexity the unique minimum over $\mathcal B$ is within $10^{-27}$ of $P_0$ and hence interior. Indeed the constrained minimizer $p$ satisfies $\ip{\nabla\Phi(p)}{P_0-p}\ge0$. Apply strong monotonicity of the gradient to the two points. At the endpoints, direct interval evaluation gives
\[
 \Phi(P_0,\lambda_-)<-1.2\cdot10^{-32},\qquad
 \Phi(P_0,\lambda_+)-\frac{\|\nabla\Phi(P_0,\lambda_+)\|^2}{2(.04)}>3.9\cdot10^{-33}.
\]
The second expression bounds the minimum from below. The minimum increases continuously and strictly, so the stated solution exists and is unique. Localization and (2) give the matching global inequality.

\parthead{Attainment}
Take $c=h_1+xB_1/\eta_1$, $d=h_2-\tau x B_2/\eta_2$ and $X$ from the equality formula in Section~\ref{sec:tests}. Normalize both lines. By Section~\ref{sec:unit}, $h,v$ are the normalized cosine and sine vectors at $(2j-N-1)\alpha$ with $\cot\alpha=\sqrt q$. The rational checker \texttt{asymmetric\_check.py} gives all 30 allowed determinants above $.04$, the other five zero, and $1-o^2\in(.00018147,.00018148)$. This interior plane differs from $u$. Strictness in Sections~\ref{sec:seven}--\ref{sec:localize}, uniqueness of the polynomial minimum and the equality case of (2) exclude any other minimizing plane. Its rows, rounded, are
{\small
\[
\begin{pmatrix}
 .514638&.685780&.514638&0&0&0&0\\
 -.448341&0&.448341&.511651&.192883&-.192883&-.511651\\
 0&0&0&.375051&.599447&.599447&.375051
\end{pmatrix}.
\]}

Together with Section~\ref{sec:symmetric} this completes
Theorem~\ref{thm:finite}.

\section{Passage to two intervals}\label{sec:limit}

\subsection{A fixed variational domain}\label{sec:domain}
Let both sizes grow with $N_1/N_2\to R\in(0,\infty)$, equivalently $m/n\to R$. With unit ordinary weights put
\[
 S(x)=\sin x/x,\qquad M(x)=\frac{2S(2x)}{1+S(2x)},\qquad
 L(x)=\frac{1}{(2-M(x))\sin^2x}.
\]
Here $M(x)$ is a scalar mass function. Write $\mu_i=M(x_i)$ for the solution
\[
 0<x_i<\pi/2,\qquad \mu_1+\mu_2=1,\qquad R L(x_1)=L(x_2).       \tag{5}
\]
Both functions decrease strictly on this interval. The endpoint values give existence and uniqueness. By swapping sides take $\mu=\mu_1\le1/2$, corresponding to $R\ge1$.

\parthead{A fixed domain for every ratio}
Use two copies of $\kk=L^2([-1,1],\dd q/2)$ over the reals. A bar denotes the integral with this probability measure. Let
\[
 \begin{gathered}Af(q)=\int_{-1}^1\operatorname{sgn}(q-p) f(p)\,\dd p/2,\quad
 K_i=x_i A,\\ h_i(q)=\sqrt{2-\mu_i}\cos(x_i q),\quad
 v_i(q)=\frac{\sqrt{2-\mu_i}}{s_i}\sin(x_i q).\end{gathered}
\]
Keep $s_i^2=1-\mu_i,\ t_i^2=\mu_i$ and $B_i=1/\bar h_i-h_i$. Sections~\ref{sec:tests}--\ref{sec:residuals} hold with these data by integration or the limits below. In particular $Kh=sv$ and $Kv=-sh+te$.

Take unit $c,d$ and unit $X=(X_1,X_2)$ with $X_1\perp c,X_2\perp d$. Require $c,d\ge0$ almost everywhere and
\[
 c(p)X_1(q)-c(q)X_1(p)\ge0,\qquad
 d(p)X_2(q)-d(q)X_2(p)\ge0\qquad\text{for a.e. }p<q .
\]
Use the wedge in Section~\ref{sec:lines} in the Hilbert exterior power, with the determinant inner product. Put $u$ equal to the frame $(h_1,h_2,X_*)$ as before. Use
\[
 H_R(p)=\sqrt R\,\bar d\,\ip{Ac}{X_1}+\bar c\,\ip{Ad}{X_2},\qquad
 H_R(u)=\sqrt R\,\bar h_2/x_1=\bar h_1/x_2,
\]
since $\bar h_i=1/(x_i\sqrt{L(x_i)})$. Then $\ell=H_R(p)/H_R(u)=\ip WX$, $o=\ip pu=\ip JX$ exactly as before.
\highlight{$\displaystyle \lim C_*(m,n)=C_\infty(R)=
 \inf_{c,d,X\,:\ o<1}\frac{1-\ell^2}{1-o^2}.$}
This formula uses two unit functions and a unit vector in the direct sum, with explicit sign conditions. In particular it retains finite excursions from the optimizer. Section~\ref{sec:convergence} proves convergence including sequences with $o\to1$.

\subsection{The continuum tangent equation}\label{sec:continuous}
On the even residuals define
\[
 g_i(\lambda)=\ip{B_i}{(\lambda^2 I-U_i)^{-1}B_i},\qquad
 k_i(\lambda)=\|(\lambda^2 I-U_i)^{-1}B_i\|^2=-\partial_\lambda g_i/(2\lambda).
\]
Here we use $B_i$ throughout. Using $e_i$ instead leaves the product $g_1g_2$ unchanged by balance. For either side with data $\mu,x$, set $\theta=x/\lambda$, $w=\cot x$. Then
\[
 \begin{aligned}
 g&=\frac{w\sin\theta}{\mu(\lambda\cos\theta-w\sin\theta)}+\frac1{1-\lambda^2},\\
 k&=\frac{w(\theta+\sin\theta\cos\theta)}
 {2\lambda\mu(\lambda\cos\theta-w\sin\theta)^2}-\frac1{(1-\lambda^2)^2}.
 \end{aligned}                                                      \tag{6}
\]
To derive this, extend $U$ to all even functions by $\widehat U f=-K^2 f+x\cot x\,\bar f$. It fixes $h$ and restricts to $U$ on $E$ since $x\cot x=\mu/\bar h^2$. One has $(\widehat U f)''=-x^2 f$ and $(\widehat U f)(1)=x\cot x\,\bar f$. Thus the positive eigenvalues are $(x/y)^2$ where $y+\arctan(y\cot x/x)=(2j-1)\pi/2$. The first angle is $x$, and the second $y$ is in $(\pi,3\pi/2)$. These conditions are sufficient by evenness and the boundary value. The operator is compact and positive. Thus $r=\rho^2=(x/y)^2$ on the residuals as an upper spectral endpoint, with $\rho<1/3$ by the angle comparison.

For $\rho<\lambda<1$ the full inverse on the constant function gives
\[
 (\lambda^2 I-\widehat U)^{-1}\bfone
 =\frac{\cos(\theta q)}{\lambda(\lambda\cos\theta-w\sin\theta)} .
\]
Integrate, divide by $\bar h^2$ and remove the contribution $1/(\lambda^2-1)$ of $h$ to obtain $g$. Differentiation gives $k$.

\parthead{A single equation}
Set $\chi(\lambda)=(1+\lambda)\sqrt{g_1g_2}$. By (3) the tangent threshold is $1-\lambda_T$, where
\[
 \chi(\lambda_T)=1,\qquad \max\rho_i<\lambda_T<.45.             \tag{7}
\]
Indeed the odd forms are positive and after rescaling by $R_i^{1/2}$ the even coupling has rank one with norm $\chi$. Each $(1+\lambda)g_i$ decreases strictly by the spectral expansion. The second cosine has nonzero mean, giving a pole at the lower endpoint on at least one side. The upper sign follows from the strict even estimate in Section~\ref{sec:weighted}, which also applies by the continuous bounds in Section~\ref{sec:marker}. At equality a null variation uses opposite signs of
\[
 z_i^*=(\lambda_T^2 I-U_i)^{-1}B_i/\sqrt{g_i(\lambda_T)}.
\]
These functions are smooth. The variation in Section~\ref{sec:cubic} is admissible and attains the tangent limit.

\subsection{Convergence of the global coefficients}\label{sec:convergence}
With $N$ equal ordinary conductances the angle per label is $x/N$ and $\sigma=\cot(x/N)$. From Section~\ref{sec:balance},
\[
 d_N=\frac{S(2x)}{S(2x/N)},\qquad \mu_N=\frac{2d_N}{1+d_N},\qquad
 \frac{\Gamma_N}N=\frac{\cos^2(x/N)}{(2-\mu_N)\sin^2 x}.
\]
The mass error is uniformly $O(N^{-2})$ and the relative error for $\Gamma_N/N$ has this order. An angle approaching zero forces the other towards $\pi/2$, incompatible with bounded positive limiting ratio. Thus the finite angles converge to (5).

\parthead{Pass between frames}
Embed a vector as its step function on $N$ equal intervals with values multiplied by $\sqrt N$. The ordinary sign matrix divided by $N$ is exactly the compression of $A$ to steps. The normalized height before dividing by the optimum, $H/(\sqrt{N_1}N_2)$, is exactly $H_{N_1/N_2}$ on the embedded frames. The finite cosines and sines of Section~\ref{sec:unit} converge in norm to $h_i,v_i$ by midpoint sampling. The compressed operators extended by zero converge in operator norm since the sign kernels differ only on same-interval squares of total measure $1/N$. In particular $H_0/(\sqrt{N_1}N_2)\to H_R(u)$ and both normalized functionals converge uniformly on embedded unit frames.

Every finite frame from the closure embeds in the stated continuum domain. Conversely average an admissible continuum frame on the mesh. The two-by-two sign conditions persist by integrating over ordered rectangles. Orthogonalize $X_i$ against its line and normalize the lines and $X$. These frames converge in norm. To see that such discrete frames belong to the closure, on each block act on both vectors by $\exp(\epsilon A_{\rm path})$ with $A_{\rm path}$ the adjacency of the path on the labels. This makes a nonzero nonnegative line strictly positive and a nonzero nonnegative two-wedge strictly positive. Indeed the induced generator on ordered pairs moves either index one step without collision, with positive sign, giving a connected graph. The exponential series gives the strict signs. For a zero wedge add a vanishing multiple of $(j c_j)_j$ to the corresponding middle vector using its smoothed line, and analogously on block two. Orthogonalization and positive normalizations preserve signs. Let $\epsilon\downarrow0$. This proves the upper limit by approximating each fixed competitor.

\parthead{Control the singular denominator}
The lower limit follows by uniform comparison whenever $1-o^2$ stays bounded below. Otherwise use a subsequence with $o\to1$. In finite notation
\[
 o^2\le\|J\|^2\le b^2s_1^2+a^2s_2^2
 =1-s_2^2\|z_1\|^2-s_1^2\|z_2\|^2.
\]
Hence both residuals tend to zero. For any fixed $\lambda_T<\lambda<.45$, $M_2$ has a uniform positive margin for large sizes. Indeed the parity projections commute with step averaging, the top lines converge, and the even operators converge in norm by Section~\ref{sec:residuals}. Thus the spectral endpoints and the two resolvent evaluations converge. The odd bound uses $t_i$ bounded away from zero. The uniformly bounded cubic and quartic terms are absorbed near the center. Apply (1) and let $\lambda\downarrow\lambda_T$. Section~\ref{sec:cubic} gives $C_\infty\le1-\lambda_T$, completing the lower limit.

\subsection{The two-mode limit and the unbalanced regime}\label{sec:unbalanced}
The slice of Section~\ref{sec:twomode} also has a simple limit.
For fixed positive ratio let $y_i\in(\pi,3\pi/2)$ solve
\[
 y_i+\arctan(y_i\cot x_i/x_i)=3\pi/2 .
\]
In \eqref{eq:slice} use $\rho_i=x_i/y_i$ and
$p_i=\rho_i\sqrt{M(y_i)/(1-M(x_i))}$ with $M$ from
Section~\ref{sec:domain}. Indeed $w_i/N_i\to\cot x_i/x_i$ and
$N\tan(y/N)=y+O(N^{-2})$ uniformly on $[\pi,3\pi/2]$ as $N$ grows.
Monotonicity gives convergence of the second angles, and the root in
\eqref{eq:slice} is simple. At $R=1$ the common $x$ satisfies $S(2x)=1/3$,
giving
\[
 x=1.13943133\ldots,\qquad y=3.72780073\ldots,\qquad
 1-\lambda_g=0.61206546\ldots .
\]

Now suppose $N_1/N_2\to\infty$. The formula for $\Gamma$ gives
$\Gamma\ge N_1\cos^2(\pi/(2N_1))/2$, forcing $x_2\to0$ and
$x_1\to\pi/2$. Thus $\Gamma\sim N_1/2$,
$x_2^2\sim2N_2/N_1$. Uniformly for $N\ge2$,
\[
 1-\mu_N(x)=(1-N^{-2})x^2/3+O(x^4),\qquad
 \mu_1\sim\frac{2N_2}{3N_1}(1-N_2^{-2}).
\]
The factor in parentheses matters when the smaller side stays fixed.
On the large side $w_1/N_1\to0$, so $y_1\to3\pi/2$,
$\rho_1\to1/3$ and $p_1\to0$. On the small side
$0\le\rho_2\le x_2/\pi\to0$ by monotonicity of $\tan z/z$,
and $p_2$ is bounded. Hence $\lambda_g\to1/3$, with the same
conclusion when $N_2=2$. This gives $\limsup C_*\le2/3$.

For the reverse inequality fix $1/3<\lambda<1/2$. We have
$t_1=s_2\to0$, $\|e_1\|\to0$, $B_2=(t_1/s_1)e_2\to0$ and
$\rho_2\to0$. Thus $M_2$ controls both even squares uniformly and both
odd squares in the $T_o$ norms. In (3) the negative quartic
coefficients tend to zero because $L_2\to0$ in norm. So do both even
cubic costs since $D_2\to0$. For the first odd cost,
$\|B_2\|/t_1\to0$ since $\|e_2\|\le\rho_2$ by projecting
$\calK_2(z,0)$ onto $v_2$ and the marker for even residual $z$.
For the second, $t_2\to1$ and $D_2\to0$. Completing the squares
as in Section~\ref{sec:weighted} leaves $M\ge0$ eventually.
Letting $\lambda\downarrow1/3$ gives $\lim C_*=2/3$.

\section{The minimum of the limiting curve}\label{sec:minimumproof}
The goal is to compare all ratios at the coefficient predicted by the
equal-size tangent equation. A bound that discards the tangent kernel
would lose uniformity near equality. We keep that direction and bound
the cubic on its orthogonal complement.

\subsection{A bound retaining the null direction}\label{sec:null}
Set $\lambda=\lambda_T(1)$ for the comparison across ratios.

For $\lambda>\max\rho_i$, an odd component on $i$ against an even one on $j$ costs, as in Section~\ref{sec:weighted},
\[
 O_i=\beta_j\left[1-\mu_i+r_i+
 \frac{(\lambda(1-\mu_i)/\sqrt{\mu_i}+r_i)^2}{\lambda^2-r_i}\right].
\]
On the even parts let $\chi=(1+\lambda)\sqrt{g_1g_2}$ and
$\chi_0=(1+\lambda)\sqrt{\beta_1\beta_2/((\lambda^2-r_1)(\lambda^2-r_2))}$.
If $\chi_0<1$, a sufficient bound for the even cost is
\[
 A_0=\sum_{i\ne j}\beta_j\left[r_i+
 \frac{\max(\beta_i,r_i)^2}{(1-\chi_0)(\lambda^2-r_i)}\right].
\]
Indeed $M_2$ controls the two $R_i$ forms with factor $1-\chi_0$. Complete as in Section~\ref{sec:weighted}.

\parthead{A finer even bound}
Define, using the data at the trial $\lambda$,
\[
 Y_i=R_i^{-1}B_i/g_i,\quad j_i=\|Y_i\|=\sqrt{k_i}/g_i,\quad
 d_i=D_i(Y_i)=\lambda^2j_i^2-1/g_i-1,\quad \Delta_i=d_i\sqrt{g_i}.
\]
Decompose $z_i=w_i+Y_i u_i$ on $E_i$, where $u_i=B_i(z_i)$ as in Section~\ref{sec:tests}. This is $R_i$-orthogonal with $B_i(w_i)=0$. In the cubic use the identity
\[
 D_i(z_i)=d_i u_i^2+\ip{w_i}{U_i(z_i+Y_i u_i)} .
\]
The second term is paired against the $w_i$ square in $M_2$. Completing these squares and including the negative quartics costs at most
\[
 A_\perp=\sum_{i\ne j}\beta_j\left[r_i+
 \frac{(1+j_i\sqrt{\beta_i})^2 r_i^2}{\lambda^2-r_i}\right].
\]
What remains of $M_2$ is the form with diagonal $1$ and off-diagonal $\chi$ on $(b u_1/\sqrt{g_1},a u_2/\sqrt{g_2})$. The corresponding cubic is $-2u_1u_2$ times the dot product of this vector with $(\Delta_1,\Delta_2)$. Diagonalizing into difference and sum gives the cost
\[
 A_\parallel=\beta_1\beta_2\left[
 \frac{(\Delta_1-\Delta_2)^2}{2(1-\chi)}+
 \frac{(\Delta_1+\Delta_2)^2}{2(1+\chi)}\right].                 \tag{8}
\]
At $\chi=1$ with equal $\Delta_i$, omit the first summand. This separates the potential singularity in one scalar quotient. It suffices that both $O_i$ and one of $A_0,A_\perp+A_\parallel$ are below $\lambda^2$, using each estimate within its stated range.

\subsection{The unique minimum at equal sizes}\label{sec:minimum}
Let $x_0$ solve $S(2x_0)=1/3$. Take $\lambda_0$ from (6)--(7) at the common $x_0$, so $(1+\lambda_0)g(1/2,\lambda_0)=1$. The following strict intervals are checked by endpoint signs,
\[
 \begin{aligned}
 1.13943133003791415634&<x_0<1.13943133003791415636,\\
 .39490140459705303900&<\lambda_0<.39490140459705303901 .
 \end{aligned}
\]
Use $\lambda=\lambda_0$ throughout this subsection. The side functions for the checks are
\[
 \beta=\frac{x^2}{(2-\mu)\sin^2x}-1,\quad r=(x/y)^2,
 \quad S(2x)=\frac{\mu}{2-\mu},\quad y+\arctan(y\cot x/x)=3\pi/2 .
\]
The interval proof in Section~\ref{sec:intervals} gives both $O_i<.154$ over $0<\mu=\mu_1\le1/2$, and $\chi_0<.9$, $A_0<.12$ over $0<\mu\le.30$. These costs fit within $\lambda_0^2>.1559$.

\parthead{Resolve the nearly symmetric range}
On $.30\le\mu_i\le.70$, derivatives taken in the mass at fixed $\lambda_0$ satisfy
\[
 (\log g)''<-6,\qquad |\Delta|<1.5,\qquad |\Delta'|<4.        \tag{9}
\]
These are one-variable interval tests, also in Section~\ref{sec:intervals}. For $h=1/2-\mu_1\in[0,.20]$, apply the second derivative bound on either side of $1/2$. The linear terms cancel, yielding
\[
 \log\chi\le-3h^2,\qquad 1-\chi\ge 1-\exp(-3h^2)\ge2.5h^2,\qquad
 |\Delta_1-\Delta_2|\le8h .
\]
The exponential bound follows by concavity in $h^2$ and the value at $.04$. Hence $A_\parallel\le17.3\,\beta_1\beta_2$ by (8), including the convention at $h=0$. Also $j_i\sqrt{\beta_i}\le1.21$. Indeed for eigenvalues of $R_i^{-1}$ in $[a,b]$ the second moment under the normalized $B_i$ spectral measure is at most $(a+b)$ times the mean minus $ab$. Dividing by the squared mean gives at most $(a+b)^2/(4ab)$. Take $a=1/\lambda^2,b=1/(\lambda^2-1/9)$. With these bounds Section~\ref{sec:intervals} gives $A_\perp+A_\parallel<.13$.

\highlight{$\displaystyle C_\infty(R)\ge 1-\lambda_0
 =.6050985954029469609961\ldots,\qquad\text{with equality exactly at }R=1.$}
Indeed (1) proves the lower bound and the tangent gives equality as an infimum for equal sizes. For each other fixed ratio, $\chi<1$ and the actual costs have strict margins. By continuity one can decrease $\lambda$ a little in the applicable test of Section~\ref{sec:null}. This gives the strict inequality without requiring a uniform gap as $R\to1$.

\subsection{A finite step below each asymmetric tangent threshold}\label{sec:cubic}
Here use the trial value $\lambda=\lambda_T(R)$ from (7). For fixed $R$ set
\[
 c=h_1+\epsilon z_1^*,\qquad d=h_2-\epsilon z_2^*,\qquad X=Z/\|Z\| ,
\]
normalizing the lines after computing $X$. Section~\ref{sec:continuous} gives an explicit direction on each side,
\[
 z^*(q)=\frac{h(q)-\cos(\theta q)/\alpha}{\sqrt g(1-\lambda^2)},
 \qquad \theta=x/\lambda,\qquad \alpha=\ip{h}{\cos(\theta\,\cdot)} .
\]
Indeed the coefficient of $h$ comes from removing its full inverse contribution and orthogonality gives the other coefficient. In particular $\alpha\ne0$. All functions vary smoothly in $\epsilon$ in the $C^1$ norm. At zero the lines are positive on the whole compact interval and the ratios of the middle components to their lines are $\tan(x_i q)$ with strictly positive derivatives. Both signs of every sufficiently small step are therefore admissible.

Because $B_i(z_i^*)=\sqrt{g_i}$, substitution into (3) yields
\[
 M_2=0,\qquad M_3=2\epsilon^3\sqrt{g_1g_2}\,(\Delta_1-\Delta_2).
\]
Since $\|J\|=1$ before normalization, $1-o^2\ge1-1/\NN$ has exact order two. By (1),
\[
 1-\ell^2-(1-\lambda)(1-o^2)=M/\lambda+O(\epsilon^4).
\]
Thus this curve attains the tangent limit for every $R$.

\parthead{The sign away from symmetry}
For $0<\mu_1<1/2$ one has $\Delta_1<\Delta_2$. Section~\ref{sec:intervals} verifies this at the varying root (7). The following useful expression avoids evaluating $g_1$ near a pole. Set $\zeta=1/\sqrt g$, $a=x\cot x$. Then
\[
 \begin{aligned}
 \Delta&=L_1/\zeta+L_2 \zeta+L_3\zeta^3,\\
 L_1&=\frac{a\mu(1-\lambda^2)}{2\lambda^2},\quad
 L_2=\frac{a(1-\mu)}{\lambda^2}-\frac{5-\lambda^2}{2(1-\lambda^2)},\\
 L_3&=\frac{1+a((1-\mu)^2-\lambda^2)/(\mu\lambda^2)}{2(1-\lambda^2)} .
 \end{aligned}                                                      \tag{10}
\]
For verification insert $f=\mu(g-1/(1-\lambda^2))$ into (6). Then
$2\mu(\lambda^2 k+\lambda^2/(1-\lambda^2)^2)=f+(2/\mu-a)f^2+a(1+f)^2/\lambda^2$
since $x\tan x=2/\mu-1-a$. Expand $\lambda^2 k-g-g^2$ to get (10). At tangency $\zeta_1=(1+\lambda)\sqrt{g_2}$.

For $R>1$ choose small positive $\epsilon$. The negative cubic implies $C_\infty(R)<1-\lambda_T(R)$. Swapping the sides handles $R<1$. For $R=1$ the cubic cancels and Section~\ref{sec:minimum} gives the exact tangent value globally.

\subsection{Interval estimates on the full mass range}\label{sec:intervals}
The following scalar tests use outward interval arithmetic. The accompanying \texttt{limit\_check.py} uses 192-bit Arb balls \cite{Arb}. It bisects closed rational intervals until the inequalities hold over each entire interval. Machine arithmetic proposes angle brackets only. Signs at both endpoints are required again in Arb. The inverse $x(\mu)$ decreases, $y$ increases in $x$, and $\beta$ increases in $x$ by Section~\ref{sec:marker}.
\begin{center}
\begin{tabular}{@{}llrr@{}}
\toprule
Mass range & Test & Intervals & Max.\ depth\\
\midrule
$[.05,.30]$ & $O_i<.154,\ \chi_0<.9,\ A_0<.12$ & 18 & 6\\
$[.30,.50]$ & $O_i<.154,\ A_\perp+17.3\beta_1\beta_2<.13$ & 70 & 7\\
$[.30,.70]$ & (9) via (6) & 1516 & 12\\
$[.05,.15]$ & $\Delta_1<\Delta_2$ via spectral bounds & 4 & 2\\
$[.15,.45]$ & $\Delta_1<\Delta_2$ via root brackets & 1120 & 12\\
$[.45,.50]$ & $\lambda_T>.393$ and $\partial_\mu\Delta>0$ on both sides & 132 & 8\\
\bottomrule
\end{tabular}
\end{center}
The second row replaces $1+j_i\sqrt{\beta_i}$ by $2.21$. For derivatives use degree-two series in the mass. If the linear and quadratic coefficients of $M(x+h)$ are $a,b$, the inverse coefficients are $1/a,-b/a^3$. This computes derivatives at every point in the input interval.

\parthead{The endpoint omitted from the table}
For $0<\mu=\mu_1\le.05$, Taylor bounds on $S(2x_2)$ give
$3\mu/(1+\mu)\le x_2^2\le4\mu$. For the upper bound use $S(2\sqrt{4\mu})\le1-8\mu/3+32\mu^2/15<1-2\mu<(1-\mu)/(1+\mu)$. The absolute slope of $\cos\sqrt u$ on $[0,x_2^2]$ lies between $S(x_2)/2$ and $1/2$. Pairwise variance thus gives
\[
 x_2^4/45\le\beta_2\le x_2^4/(45S(x_2)^2),\qquad
 .18\mu^2<\beta_2<.40\mu^2,\quad r_2<.41\mu .
\]
Use $\beta_1<1/4,r_1<1/9$ in the first row's expressions. This gives $O_1<.09,O_2<.03,\chi_0<.3,A_0<.01$ after cancelling the $\mu$ denominator. At the tangent root, $.31<\rho_1<\lambda_T\le\lambda_0$ since $x_1>1.5$. Also $x_1\cot x_1<1.27\mu$. In (10) this gives $L_1<6.61\mu^2,L_2<0,L_3<9$. The bounds below give $1.49\mu<\zeta_1<3.1\mu$, so $\Delta_1<.26$ and $\Delta_2>.96$.

\parthead{Verifying the three sign rows}
Use $\beta_2/\lambda^2\le g_2\le\beta_2/(\lambda^2-r_2)$ and $d_2\ge(1-2\mu)/\mu$ since $U_i\succeq (\mu_i/(1-\mu_i))B_iB_i^{\mathsf T}$ by projecting $Pz$ on $v$. For row four enclose $\zeta_1=(1+\lambda)\sqrt{g_2}$ using these bounds at $\lambda_0$ and $\rho_1$, respectively. For row five verify $\chi(.345)>1$, narrow $[.345,\lambda_0]$ by strict signs of $\chi-1$, and compare (10) for side one against (6) for side two. For row six verify $\chi(.393)>1$ and use ten equal $\lambda$ intervals covering $[.393,.395]$. The positive derivative gives the strict sign for $\mu<1/2$ in this last row.

For example the bound in row four compares (10) with
$(1-2\mu)\sqrt{\beta_2}/(\mu\lambda_0)$.
For its left side the checker uses $L_1/\zeta_{\min}+L_2 \zeta_{\min}+L_3 \zeta_{\max}^3$, where
$\zeta_{\min}=(1+\lambda_0)\sqrt{\beta_2}/\lambda_0$ and
$\zeta_{\max}=(1+\rho_1)\sqrt{\beta_2/(r_1-r_2)}$. It verifies $r_1>r_2$, $L_2<0<L_3$.

\subsection{A certified bracket at ratio two}\label{sec:ratio}
At $R=2$ the solution has $\mu_1=.2996917035792466\ldots$ and the tangent coefficient is $.62312292588773\ldots$. We give an explicit bracket, sharpened further in Section~\ref{sec:gap}.
\highlight{$\displaystyle .62225\le C_\infty(2)<.622997<1-\lambda_T(2).$}

\parthead{A sharper odd test for the lower bound}
Take $\lambda=.37775$. Direct evaluation in (6)--(8) gives $\chi<.988$ and $A_\perp+A_\parallel<.142<\lambda^2$. To control the odd cost more precisely, use the odd matrices $R,D_i,L_i$ on one side and set $V_0=s^2vv^{\mathsf T}$, $A_0=\lambda^2 I+\lambda C V_0$. Then $D_i=A_0-R$, so
\[
 L_i+D_i R^{-1}D_i=A_0R^{-1}A_0-\lambda^2 I+C^2 V_0.
\]
We need $\beta_j$ times this operator below $\lambda^2 I$. Put
\[
 \kappa=\frac{\lambda^2}{1+\beta_j},\quad
 \nu=\frac{(\lambda^2+\lambda C s^2)^2}
 {\mu_i(\lambda^2(1+1/\beta_j)-C^2s^2)}-\beta_j\kappa .
\]
By inversion of the positive diagonal bound on $A_0R^{-1}A_0$ and congruence by $T_o^{-1}$, the required test becomes
$\kappa I-T^{\mathsf T}T\succ\nu vv^{\mathsf T}$ with $T=PT_o^{-1}$. As $TT^{\mathsf T}=U$ and $Tv=e$, the rank-one test gives
\[
 \kappa>r_i,\qquad
 \nu\ip v{(\kappa I-T^{\mathsf T}T)^{-1}v}
 =\frac{\nu}{\kappa}\left(1+\frac{\mu_i}{1-\mu_i}g_i(\sqrt\kappa)\right)<.56<1
\]
on each side. This proves the lower bound via (1).

\parthead{The upper bound from explicit functions}
Take $\epsilon=.0045$ in Section~\ref{sec:cubic}. In its formula write $h_0=\sqrt{2-\mu_i}$, $h_{\min}=h_0\cos x_i$,
$U=(h_0+1/|\alpha|)/[\sqrt g(1-\lambda^2)]$,
$V=(h_0 x_i^2+\theta^2/|\alpha|)/[\sqrt g(1-\lambda^2)]$.
Then $|z_i^*|\le U,\ |(z_i^*)'(q)|\le Vq$ for $0\le q\le1$. The perturbed line $c_i$ satisfies $c_i>.27$ and $-c_i'(q)\ge(h_0x_i\sin x_i-\epsilon V)q>.6q$ for $q>0$. Furthermore
\[
 Z_i'/x_i=(1+u_j)c_i-C h_i
 \ge (\lambda-\epsilon\sqrt{g_j})h_{\min}-(1+\epsilon\sqrt{g_j})\epsilon U>.07.
\]
Thus $Z_i/c_i$ is strictly increasing by parity and $Z_i(0)=0$. This proves admissibility. For evaluation set $a_i=k_i/g_i$, $p_i=\lambda^2 a_i-1-\mu_i g_i$. Use $M_3$ in Section~\ref{sec:cubic} and $M_4=\epsilon^4(\lambda^2 a_1 a_2-g_2p_1-g_1p_2)$, so $\|Z\|^2=\lambda^2\NN-M_3-M_4$. Then $o=(\lambda+\epsilon^2\sqrt{g_1g_2})/(\sqrt\NN\|Z\|)$, $\ell=\|Z\|/\sqrt\NN+Co$. The ratio is in $(.622996,.622997)$ by \texttt{ratio\_two()} in the interval checker.

\subsection{Attainment and discrete consequences}\label{sec:attain}
For $R\ne1$ the infimum in Section~\ref{sec:domain} is attained. Indeed the argument in Section~\ref{sec:convergence} with fixed continuum data excludes a minimizing sequence tending to $u$ by Section~\ref{sec:cubic}. Pass to weak limits of the bounded triples $(c,d,X)$. The wedge converges weakly to the wedge of those limits, since pairings against simple tensors converge and their span is dense. The weak limits of the two pure lines and the two ordered two-wedges stay nonnegative. Height and overlap converge because both are bounded linear functionals of the wedge, the height having a square-integrable kernel on each sector.

Let $C=C_\infty(R)$ and let the limiting wedge be $p$. Then
$\ell(p)^2-C\,o(p)^2=1-C>0$ by taking the limit of the minimizing identity. Thus $p\ne0$ and $\|p\|\le1$. Normalize the pure lines, subtract their projections from the middle components and normalize the remaining middle vector. This gives the admissible wedge $p/\|p\|$ with the same signs. Applying the defining inequality to it forces $\|p\|\ge1$. Hence convergence of the unit wedges was strong, the limit differs from $u$ and it realizes $C$. At $R=1$, (1) instead forces strict inequality off $u$.

\parthead{Even a one-label imbalance eventually separates}
For a fixed limiting ratio different from one, the strict separation holds for all sufficiently large finite members by Section~\ref{sec:convergence} and convergence of the tangent roots. It persists for unequal sizes approaching ratio one. Here is the extra estimate needed because the limiting gap vanishes.

For finite $N$ equation \eqref{eq:finiteg} gives precisely the formula
for $g$ in (6) with $\theta=N\arctan(\tan(x/N)/\lambda)$,
$\mu=\mu_N$ and $w=\cot x$ in that formula. Here the latter $w$ is
the marker conductance divided by $\sigma$.

Near $(\mu,\lambda)=(1/2,\lambda_0)$ both $g$ and $\partial_\lambda g$ at fixed mass differ from their limits by $O(N^{-2})$ by the angle expansion and inversion in Section~\ref{sec:convergence}. Hence so does $\Delta$. The tangent root converges to $\lambda_0$ by strict bracketing in (7). Write $N=\min N_i$. For $N_1>N_2$ the logarithmic balance in (5) has error $O(N^{-2})$ while $\log(N_1/N_2)\gtrsim 1/N$. Since $\log L(x(\mu))$ has strictly positive derivative near $1/2$, this gives $\mu_2-\mu_1\gtrsim1/N$. The strictly positive mass derivative of $\Delta$ in Section~\ref{sec:intervals} is uniformly bounded away from zero near the center. It dominates both $O(N^{-2})$ errors, so the finite cubic still separates. For equal finite sizes growing to infinity the costs of Section~\ref{sec:null} at the finite tangent root converge with the difference term omitted. Their strict margins imply eventual equality with the tangent coefficient.

\section{Quantifying the tangent error}\label{sec:computations}

\subsection{Localizing near symmetry}\label{sec:branch}
The cubic calculation gives a quantitative refinement. With $h=1/2-\mu_1$ now signed, the global coefficient is analytic for $R$ near one. It satisfies
\[
 \begin{aligned}
 1-\lambda_T(R)&=C_\infty(1)+a_T h^2+O(h^4),\\
 C_\infty(R)&=1-\lambda_T(R)-a_G h^2+O(h^4),\\
 .46165235&<a_T<.46165237,\qquad .00574560<a_G<.00574562 .
 \end{aligned}
\]
\highlight{$C_\infty(R)=C_\infty(1)+\kappa(\log R)^2+O((\log R)^4)$,
\qquad $.04372745<\kappa<.04372747$.}

\parthead{Why the calculation is global}
For $h=0,\lambda=\lambda_0$, the proof in Section~\ref{sec:minimum} gives $M\ge0$ even for arbitrary real lines. For unit lines choose the sign of $X$ making $\ell\ge0$. Since $\lambda+Co\ge\ell$, (1) bounds the residual below by $\lambda C(1-o)^2$, regardless of the sign of $o$. As the parameters approach these central values the functionals change uniformly over all unit frames. Any sequence with nonpositive squared residual must therefore have $o\to1$. Section~\ref{sec:convergence} forces both line residuals to vanish. Thus all possible failures and equalities of (2) are localized to the chart $a=b=1$ near the center. This argument also applies to the unrestricted linear spaces in the Schur test.

\parthead{Minimize in the directions transverse to the tangent}
Put $\eta=\lambda-\lambda_T(R)$. Use the tangent data of Section~\ref{sec:continuous} at the current masses and at $\lambda_T(R)$, and write
\[
 z=(z_1,z_2)=\epsilon e_h+w,\qquad e_h=(z_1^*,-z_2^*),\quad
 \epsilon=\tfrac12\big(B_1(z_1)/\sqrt{g_1}-B_2(z_2)/\sqrt{g_2}\big).
\]
Here $w$ lies in the kernel of the displayed linear functional. The data are analytic by (5)--(7), with strictly negative root derivative in (7). The moving spaces may be identified by orthogonal projection from their central spaces, invertible nearby since the finitely many defining normals vary continuously and analytically. On this complement $M_2$ is uniformly coercive at $\eta=0$ by the rank-one decomposition of Section~\ref{sec:null} and the odd bound.

Apply the analytic implicit function theorem to $\partial_w\pp=0$ with $\pp$ from (2). The complementary Hessian is boundedly invertible by coercivity. This gives the unique local minimum in $w$, with $w=O(\epsilon^2+|\eta\epsilon|)$ since the tangent is a null vector at $\eta=0$. Shrink the fixed neighborhood so the complementary Hessian stays positive with a uniform margin. Substituting this minimum gives $\epsilon^2 G(\epsilon,h,\eta)$ analytically, since the constant and linear terms vanish. The expansion is
\[
 G=A\eta-Bh\epsilon+Q\epsilon^2+o(|\eta|+h^2+\epsilon^2).
\]
There is no pure $h$ term at any order since $G(0,h,0)=0$. Section~\ref{sec:fourth} computes $A,B,Q$.

\subsection{The fourth-order calculation}\label{sec:fourth}
Use equal-side data at $\lambda=\lambda_0$, with $z=z_i^*$, $g=g_i$, $k=k_i$, $a=k/g=\|z\|^2$ and $\mathcal R=\lambda^2 I-U$ on $E$. Put
\[
 f=\ip z{(U-B_iB_i^{\mathsf T})z}=\lambda^2a-1-g,\qquad
 p=f+g/2,\qquad E_0'=2\lambda a-g .
\]
Differentiating $M_2$ in $\lambda$ on $(z,-z)$ gives $A=2E_0'$. Differentiating the cubic in Section~\ref{sec:cubic} in $h$ gives $B=4g\,\partial_\mu\Delta$ since the two masses change in opposite directions. The raw fourth-order coefficient of (2) is $\lambda^2a^2-2gp+(1-\lambda)(E_0')^2$ by (3) and $D-\ip WJ=E_0'\epsilon^2+O(\epsilon^4)$.

\parthead{Account for the change of direction}
The derivative of $M_3$ at $(z,-z)$ on $(w_1,w_2)$ is $2\ip{L}{w_1+w_2}$ with
\[
 L=2\sqrt g\,(U-B_iB_i^{\mathsf T})z-fB_i
   =2\lambda^2\mathcal R^{-1}B_i-(2+2g+f)B_i .
\]
Thus the fourth-order minimization against $M_2$ uses only the sum direction. For equal corrections $(w,w)$ at order $\epsilon^2$ the expression to minimize is
$2\ip w{(\mathcal R+g^{-1}B_iB_i^{\mathsf T})w}+4\ip Lw$.
By rank-one inversion the amount subtracted is
\[
 J=2\ip L{\mathcal R^{-1}L}-\ip{B_i}{\mathcal R^{-1}L}^2/g,\qquad
 Q=\lambda^2a^2-2gp+(1-\lambda)(E_0')^2-J.
\]
All quantities use (6) and its derivatives, since $\ip{B_i}{\mathcal R^{-3}B_i}=(\partial_\lambda^2 g+2k)/(8\lambda^2)$. The interval check gives $22.7408<A<22.7409$, $7.6584<B<7.6585$, $1.0621<J<1.0622$, $112.2208<Q<112.2209$.

\parthead{The selected branch}
By $A,Q>0$, the equations $G=\partial_\epsilon G=0$ determine analytic $\eta(h),\epsilon(h)$ with $\epsilon=Bh/(2Q)+O(h^2)$ and $\eta=B^2 h^2/(4AQ)+O(h^4)$. Swapping sides makes $\eta$ even. Strict convexity of $G$ in $\epsilon$ near zero and Section~\ref{sec:branch} prove the global inequality at this value. For all sufficiently small $h\ne0$ the resulting second equality is admissible. Indeed the odd corrections vanish by reflection symmetry and uniqueness. At the stationary point $\pp$ on even residuals depends only on $\|z_i\|^2,B_i(z_i),\ip{z_i}{U_i z_i}$. The partial derivative in the squared norm tends to $\lambda_0^2>0$, and that in $B_i(z_i)$ tends to zero. Stationarity thus implies $z_i\to0$ in $C^1$ since $U_i$ maps $L^2$ boundedly into $C^1$. The equality vector in Section~\ref{sec:tests} then converges in $C^1$ as well. Apply the strict slope test in Section~\ref{sec:cubic}.

Finally $\partial_\lambda\log\chi=-A/2$ at the center, so (7) gives $a_T=-(\log g)_{\mu\mu}/A$. With $a_G=B^2/(4AQ)$, (5) yields $\kappa=(a_T-a_G)/(2\partial_\mu\log L(x(\mu)))^2$ at $\mu=1/2$. All three brackets in Section~\ref{sec:branch} use \texttt{local\_expansion()}.

\subsection{The error of the tangent approximation}\label{sec:gap}
The scalar equation (7) also gives a uniform approximation to the full variational formula.
\highlight{For every $R\ne1$,
$\displaystyle 0<1-\lambda_T(R)-C_\infty(R)<10^{-3}.$\\
The gap is zero at $R=1$.}

For the upper estimate it suffices to find, at each mass, a trial $\lambda$ for which the linear test succeeds and $\lambda-.001<\lambda_T$. On $.01\le\mu_1\le.50$ the script \texttt{gap\_check.py} does this on 21,444 closed rational intervals, at subdivision depths up to 14. For each interval it uses one trial number. It checks $\lambda>\max\rho_i$ and either $\lambda-.001<\rho_1$ or that this shifted argument exceeds both $\rho_i$ and has $\chi>1$. For the even part it checks either $\chi_0<1$ and $A_0<\lambda^2$ or $\chi<1$ and $A_\perp+A_\parallel<\lambda^2$. For each odd part it checks the rank-one criterion in Section~\ref{sec:ratio} or $O_i<\lambda^2$. The proposed number is immaterial until all the interval tests succeed.

For $0<\mu=\mu_1\le.01$ take $\lambda=\rho_1+.00099$. By Section~\ref{sec:intervals}, $.31<\lambda<.33434$ and $\lambda^2-r_1>q=2(.31)(.00099)$. Substitute $\beta_1\le1/4,r_1\le1/9,\beta_2\le v=.4\mu^2,r_2\le.41\mu$. This gives $\chi_0<.57,A_0<.011,O_2<.004$. In the rank-one test for side one use
\[
 \kappa-r_1\ge\frac{q-v/9}{1+v},\quad
 g_1(\sqrt\kappa)\le\frac{1}{4(\kappa-r_1)},\quad
 \nu\le\frac{(.33434^2+.33434(1-.31))^2\cdot .4\mu}{.31^2-v}.
\]
This gives a rank-one value below $.27$. These bounds finish the proof together with Section~\ref{sec:cubic}.

\parthead{Bounds at specified ratios}
The program \texttt{bracket.py} also works directly at a given ratio. The following bounds are rounded outwards. Exchanging the blocks gives the same results at reciprocal ratios.
\begin{center}
\begin{tabular}{@{}rccc@{}}
\toprule
$R$ & Global lower & Global upper & Tangent lower\\
\midrule
$1.01$ & $.60510266094$ & $.60510292519$ & $.60510297922$\\
$1.25$ & $.60711429068$ & $.60724002897$ & $.60726534024$\\
$1.5$ & $.61153762360$ & $.61190246734$ & $.61197310289$\\
$2$ & $.62225916872$ & $.62299683896$ & $.62312292588$\\
$3$ & $.63987364069$ & $.64061926614$ & $.64070728065$\\
$10$ & $.66405572743$ & $.66407928652$ & $.66407952793$\\
$100$ & $.66664270508874$ & $.66664270768711$ & $.66664270768728$\\
\bottomrule
\end{tabular}
\end{center}
Lower bounds use Sections~\ref{sec:null} and~\ref{sec:ratio} at a verified trial value. For an upper bound take the lines in Section~\ref{sec:cubic} and the normalized vector $W-tJ$ with $t=C\ip WJ/D$ at the tangent root. The code checks $0<t<C$, so the slope estimates in Section~\ref{sec:ratio} still suffice. The table makes no assumption of monotonicity in $R$.

For small differences write $n=\NN-1$, $w=\ip WJ-1$ and $Y=W-tJ$. Since $\|J\|=1$, $\|W\|^2-\ip WJ^2=\lambda^2 n-M-2\lambda w-w^2$. Using $TY=\lambda\NN W$ for $T$ in Section~\ref{sec:tests}, the code evaluates the gap without subtracting nearly equal ratios,
\[
 C-\frac{1-\ell^2}{1-o^2}
 =\frac{-\pp(\lambda\NN-\pp)}
 {\NN(\lambda^2 n-M-2\lambda w-w^2)+n(1+w-t)^2}.
\]

\subsection{The tangent equation near a pole}\label{sec:pole}
The endpoint of the limiting curve admits a sharper comparison. Take $R\to\infty$ after the fixed-ratio limit, or replace $R$ below by $1/R$ for the other end. Write $C_T=1-\lambda_T$.
\highlight{$\displaystyle
 \frac23-C_\infty(R)=\frac{32}{135R^2}+O(R^{-3}),\qquad
 C_T(R)-C_\infty(R)=\frac{16384}{99225R^6}+O(R^{-7}).$}
In particular the improvement stays positive even when it is tiny relative to the departure from $2/3$. The two scales come from the pole of one resolvent and the vanishing cubic of the other side.

\parthead{The tangent equation near the pole}
Let $\mu=\mu_1\downarrow0$. Equations (5) and $S(2x_2)=(1-\mu)/(1+\mu)$ give
\[
 x_1=\pi/2-\pi\mu/4+O(\mu^2),\quad x_2^2=3\mu+O(\mu^2),\quad
 \mu=2/(3R)+O(R^{-2}).
\]
Both $x_1$ and $x_2^2$ are analytic in $\mu$ by inversion. So are the even operators, including at zero, by the cosine formula and $K_i^{\mathsf T}K_i=-x_i^2 A^2$. On side two
\[
 B_2=\mu b_0+O(\mu^2),\qquad b_0(q)=(3q^2-1)/2,\qquad
 \|b_0\|^2=1/5,\quad \|A b_0\|^2=2/105,\quad r_2=O(\mu).
\]
On side one set $t=\cot x_1/x_1=O(\mu)$. The angles $x_1,y_1$ satisfy $z+\arctan(tz)=\pi/2,3\pi/2$ respectively. Thus $\rho_1=1/3+O(\mu^3)$. The normalized second cosine tends, up to sign, to $\sqrt2\cos(3\pi q/2)$. Its squared pairing with $B_1$ is $1/9+O(\mu)$ by integrating. The next eigenvalue stays separated since the next angle tends to $5\pi/2$.

At fixed $\lambda>1/3$ below one, $\chi\to0$, so $\lambda_T\to1/3$. At the tangent root, $g_2\sim9\mu^2/5$ and $g_1=(1/9+O(\mu))/(\lambda_T^2-r_1)+O(1)$. By (7) we get
\[
 \lambda_T^2-r_1\sim(16/45)\mu^2,\qquad
 \lambda_T=1/3+(8/15)\mu^2+O(\mu^3).
\]
Indeed the first equivalence gives $\lambda_T=1/3+O(\mu^2)$, making the relative error in $g_2$ of order $\mu$ by its spectral bounds.

\parthead{The normalized null vector}
At $a=b=1$ let $(f_1,f_2)$ be the even null direction with $\|f_1\|=1$ and $B_1(f_1)>0$. At $\mu=0$ the even form $M_2$ has a simple kernel on the first side only and a positive margin on its complement. Its derivative on this unit vector in $\lambda$ is $2/3$. Consequently $\lambda_T$ and the null vector are analytic through zero. Indeed solve the complementary equation by inversion, then the scalar equation by the implicit function theorem. Hence
\[
 B_1(f_1)=1/3+O(\mu),\qquad
 f_2=-(1+\lambda_T)B_1(f_1)R_2^{-1}B_2=-4\mu b_0+O(\mu^2).
\]

\subsection{Localization as one mass vanishes}\label{sec:localtail}
The odd quadratic margin degenerates here. We show that any failure of (2) would give a failure on small even residuals. Throughout take $\lambda=\lambda_T+\eta$ with $0\le\eta\le 3\mu^6$.

\parthead{The odd parts of the linear test}
For side two $O_2=O(\mu)$ in Section~\ref{sec:null}. On side one the rank-one test of Section~\ref{sec:ratio} has
\[
 \kappa-r_1\sim\mu^2/3,\qquad \nu\sim\mu/5,\qquad
 g_1(\sqrt\kappa)\sim 1/(3\mu^2).
\]
These follow by $\beta_2\sim\mu^2/5$, Section~\ref{sec:pole} and the same pole expansion. The diagonal denominator is positive and the test value tends to $3/5<1$. Thus $M\ge M_e$, the value on the even parts. As in Section~\ref{sec:seven} the comparison is strict with nonzero odd residuals when both line coefficients are nonzero.

\parthead{A necessary size relation}
Write $p_i=\|z_{i,\mathrm{even}}\|$ and use $a,b$ again for the two line coefficients. In $M_e$ the quartic is bounded below by $(1/9-o(1))p_1^2p_2^2$, since $L_i\le r_i I$ on $E_i$. The two unsigned cubic terms are bounded above by
\[
 2|b|\,p_1^2p_2\,\mu(.235/\sqrt5+o(1)),\qquad
 2|a|\,p_1p_2^2 O(\mu),
\]
since $\|D_1\|\le .235$ and $\|D_2\|=O(\mu)$. Spend $.05p_1^2p_2^2$ on each cubic by completing squares. This leaves, for fixed $c,K>0$ and all small $\mu$,
\[
 M_e\ge c(\mu^2 b^2p_1^2+a^2p_2^2+p_1^2p_2^2)-K\mu |ab|p_1p_2.
\]
Indeed $16/45>.235^2/(5\cdot .05)$ and $\lambda^2-r_2\to1/9$. A failure or nontrivial equality requires $M_e<0$ by (1). Rescale to $a=b=1$. Now $p_2\asymp\mu p_1$, $p_1=O(1)$ and $M_e\ge-O(\mu^2p_1^2)$.

\parthead{The exact correction forces a small even part}
Write $E=D-\ip WJ$, and use subscript $e$ for even values. Then $D_e\asymp1$ and
$E_e=\lambda(p_1^2+p_2^2+p_1^2p_2^2)+u_1u_2\asymp p_1^2$ since $u_2=O(\mu^2p_1)$. If $r,s$ are the two squared odd norms, set $L=r+s+rs$. Section~\ref{sec:localize} with $x^2,y^2$ replaced by $p_1^2,p_2^2$ and $\eta_1 x,\eta_2 y$ by $u_1,u_2$ gives
\[
 D\lesssim1+L,\qquad E-E_e\gtrsim \mu r+s+rs .
\]
Indeed the coefficient for $r$ is at least $\lambda\mu-|u_2|$ and for $s$ at least $\lambda(1-\mu)-\mu|u_1|$. Hence $E^2/D\gtrsim\min(p_1^4,\mu p_1^2)$ by splitting at $L=1$ and using the cross term above one. For $\pp\le0$ this forces $p_1=O(\mu)$. Now $E_e=O(\mu^2)$, so $E\ge E_e(1+(D-D_e)/(2D_e))$. The correction cannot decrease. It suffices to check (2) on the even parts near zero.

\subsection{The sixth-order improvement}\label{sec:sixth}
On the even chart of Section~\ref{sec:localtail} use $z=\epsilon(f_1,f_2)+w$, with $w$ perpendicular to this direction, and minimize (2) in $w$ as in Section~\ref{sec:branch}. At $\mu=\eta=0$ the complementary form is uniformly coercive and the cubic vanishes identically on even residuals since $B_2=0$ and $U_2=0$. The implicit minimum is analytic, with $w=O(\epsilon^2+|\epsilon\eta|)$. Write the reduced value as $\epsilon^2 G(\epsilon,\mu,\eta)$. Then
\[
 G(0,\mu,0)=0,\quad G_\eta(0,0,0)=2/3,\quad
 \tfrac12 G_{\epsilon\epsilon}(0,0,0)=2/27 .
\]
For the last equality, the transverse correction starts above order two at the endpoint, $M_4(f_1,0)=0$, and (2) contributes $(1-\lambda)\lambda^2\epsilon^4$ to fourth order.

\parthead{Compute the first surviving cubic}
At the tangent root, $D_1(f_1)=O(\mu^2)$. Indeed $f_1=B_1(f_1)Y_1$ from Section~\ref{sec:null}, and in (10) $\zeta_1\asymp\mu$, $L_1=O(\mu^2)$, $L_2,L_3=O(1)$. Thus $\Delta_1=O(\mu)$ and $d_1=O(\mu^2)$. Since $B_2(f_2)=O(\mu^2)$, this part contributes only order four in $\mu$. On side two
\[
 D_2(f_2)=x_2^2\|A f_2\|^2-\mu B_2(f_2)^2
          =(32/35)\mu^3+O(\mu^4)
\]
by Section~\ref{sec:pole}. Hence $G_\epsilon(0,\mu,0)=M_3(f_1,f_2)=-(64/105)\mu^3+O(\mu^4)$. At $\eta=0$ the complementary correction does not affect this derivative because $(f_1,f_2)$ is a null vector for $M_2$.

\parthead{The global contact}
Solve $G=G_\epsilon=0$ near zero. The implicit function theorem and the displayed coefficients give
\[
 \epsilon=(144/35)\mu^3+O(\mu^4),\qquad
 \eta=\frac{(64/105)^2}{4(2/3)(2/27)}\mu^6+O(\mu^7)
      =(2304/1225)\mu^6+O(\mu^7).
\]
Indeed $G_\epsilon=0$ first gives $\epsilon=O(\mu^3+|\eta|)$, then $G=0$ gives $\eta=O(\mu^6)$. This lies in the range of Section~\ref{sec:localtail}. As $G$ is strictly convex in $\epsilon$ nearby, localization proves the global lower bound $C_T-\eta$.

For attainment use the stationary even lines $c_i=h_i+z_i$ and the unnormalized equality vector $Y=W-C\ip WJ J/D$. The stationarity argument of Section~\ref{sec:fourth} gives $\|z_i\|_{C^1}=O(\mu^3)$ since the operators $U_i$ are uniformly bounded into $C^1$ and the scalar partial derivatives are analytic. Thus both lines are positive, even though $\min h_1\asymp\mu$. Also $Y_i/x_i$ differs from $\lambda A h_i$ by $o(1)$ in $C^1$ since $s_i v_i=x_i A h_i$. Hence
$c_i(Y_i/x_i)'-c_i'(Y_i/x_i)=\lambda(2-\mu_i)+o(1)>0$.
This proves admissibility. Substitution of $\mu=2/(3R)+O(R^{-2})$ proves both constants in Section~\ref{sec:pole}. The rate refers to the limiting curve. It does not require a uniform rate of convergence from finite sizes.

This completes the limiting comparison in Theorem~\ref{thm:limit}.
The powers of $R^{-1}$ concern the limiting curve. The direct
unbalanced argument in Section~\ref{sec:unbalanced} also allows fixed
finite size on the smaller side.

\section{The remaining rank-three trees}\label{sec:general}
Return to arbitrary positive weights. The ordered 2-sum studied above
has no ordinary label at the intersection of its two rank-two flats.
We first extend the calculation to the case where a label remains there.

\subsection{A retained common point}\label{sec:retained}
Retain an ordinary label $e$ of conductance $w_e>0$ at the common point of the two rank-two flats. The bases are the old triples and all $\{a,b,e\}$ with $a$ in the first block and $b$ in the second. Both block sizes are at least two. In a positive realization each block together with $e$ is a cyclic interval. Indeed the crossing argument of Section~\ref{sec:balance} applies to this flat and its complement. Hence the two blocks are intervals and we may use the order first block, second block, $e$.

\parthead{One extra component of the middle vector}
Append zeros to the two pure lines and append $-X_0$ to the middle row in Section~\ref{sec:lines}. The pure lines exist because projection on either flat has rank two. The extra sector of minors is $X_0 c\otimes d$. Use the same marked sides as in Section~\ref{sec:balance} with balance
\[
 \Gamma_1=\Gamma_2=\Gamma,\qquad
 \mu_1+\mu_2=1+w_e/\Gamma,\qquad q=w_e/\Gamma .
\]
The mass sum increases strictly from a value below one at the larger lower endpoint of the two $\Gamma$ ranges, up to two. The right side decreases to one. Hence there is exactly one solution and $0<q<1$.

At the proposed optimizer use $X_0=\sqrt q$, since $s_1^2+s_2^2+q=1$. Its new sector is positive. The formulas for $H_0,W,J$ in Section~\ref{sec:tests} hold after appending components
\[
 W_0=\sqrt q(a+u_1)(b+u_2),\qquad J_0=\sqrt q\,ab .
\]
No normalization of $c,d$ is needed to compute these homogeneous vectors. Expanding gives exactly (3) with just one additional term
\[
                     -q\,u_1^2u_2^2 \quad \text{in }M_4 .
\]
Indeed the new squared component subtracted in $M$ is $q(\lambda ab+b u_1+a u_2+u_1u_2)^2$. Its terms through degree three cancel the changes from $t_i^2=s_j^2+q$ in the original two components. This identity is checked symbolically in \texttt{weighted\_check.py}.

\parthead{The same first estimate}
We still have $\beta_j\le E_0\mu_i/(1-\mu_i)$ and $\sqrt{\beta_1\beta_2}\le E_0$ since $\mu_1+\mu_2\ge1$. Thus all odd bounds and the original even estimate in Section~\ref{sec:weighted} apply. The extra cost is purely even and satisfies
\[
 q\beta_1\beta_2\le E_0^2\frac{q s_1^2s_2^2}{\mu_1\mu_2}
 \le E_0^2 s_1^2s_2^2\le E_0^2/4
\]
since $\mu_1\mu_2=q+s_1^2s_2^2$. Even after this addition the exact right side in Section~\ref{sec:weighted} is below $.201$. Hence $C_*\ge11/20$ also when the common point is retained.

\parthead{A transport check}
A label shared at both interfaces can be split with opposite column signs as in Section~\ref{sec:trees}. For example put a copy of size $3/5$ between the blocks and one of size $4/5$ last. Their middle entries are $3X_0/5$ and $-4X_0/5$. Splitting the shared conductance in proportions $9/25,16/25$ preserves the height and all overlaps of lifted vectors. The numerical controls evaluate the ordered determinants directly for three such examples.

\subsection{The rank-three tree consequence}\label{sec:trees}
Consider positive realizations of trees of uniform matroids under ordinary 2-sums, with distinct gluing labels, each neither loop nor coloop. The rank of a connected tree is $1+\sum_v(k_v-1)$. Thus rank three permits one rank-three vertex or two rank-two vertices, with all other vertices of rank one.

Merge adjacent rank-one vertices, since $U_{1,a}\oplus_2 U_{1,b}=U_{1,a+b-2}$. A rank-one leaf replaces its neighbor's gluing label by parallel copies. With two rank-two vertices the path between them is now a direct edge or a single rank-one vertex between them. In the latter case its basis chooses one connector or one ordinary label. Choosing a connector yields the sectors of Section~\ref{sec:lines}. Choosing an ordinary label yields the additional sector of Section~\ref{sec:retained}, with all such labels parallel. This exhausts the supports.

\parthead{Parallel copies and order}
Retain one representative and add conductances within each class. On supported coordinates the lift multiplies each affected entry by the vector of square-root weights divided by its norm. This is an isometry. To justify even separated copies, start from one positive realization. Parallel columns are proportional, and the sign of each multiplier necessarily cancels the sorting sign for every supported replacement. Thus those same signs lift any positive reduced plane in the given order. Conversely the magnitudes of the ratios are independent of the remaining basis labels. The adjoint lift applied to any positive unit wedge is therefore a positive multiple $t p'$ of a reduced unit wedge, by positive rescaling of the representative column. On the closure this persists by compactness, allowing $t=0$. Height and overlap with the lifted optimizer both acquire the factor $t\le1$. The squared residual becomes $t^2$ times the old residual plus $(1-C)(1-t^2)$. All reduced witnesses lift. This proves exact transport for these supports without arbitrary reordering.

\parthead{The uniform rank-three vertex}
For completeness write the ordered height form as the wedge of $\gamma$ with the two-form of $A$ in Section~\ref{sec:balance}, using $\omega(c,d)=\ip{Ac}d$. Contract the plane by $\gamma/\|\gamma\|$. The result is zero or a multiple $t\le1$ of a unit simple two-vector in $\gamma^\perp$. Use the skew compression there. Its positive pair values $z$ solve $\sum_j\arctan(w_j/z)=k\pi$ for $k=1,2,\ldots$ by the bordered determinant. Indeed bordering $iz I-A$ by $\gamma,-\gamma^{\mathsf T}$ and zero corner gives $\|\gamma\|^2$ times the compressed determinant. Expansion gives the odd elementary symmetric terms, hence the sine equation. The second-to-first ratio $\rho$ is below $1/2$ by concavity, using zero if absent.

The top pair with the $\gamma$ line is positive. The recurrence in Section~\ref{sec:balance} still holds since the compression adds a common constant after dividing by $\gamma_j$. The divided complex entries are proportional to $\cos a_j\,\exp(i(2\sum_{l<j}a_l+a_j))$, the successive edge midpoints of an inscribed convex polygon since $\sum a_j=\pi$. Their triples have positive orientation. On unit simple two-vectors the square of the skew pairing is the quadratic form of the second exterior power by taking a two-by-two determinant. The top eigenline is the first pair wedge, and the remaining eigenvalues are at most $\rho$ times the top. Both squared score and squared overlap acquire $t^2$ under contraction. Thus $C_*\ge1/2$.

This tree bound is sharp. For unit $U_{3,N}$, $N\ge5$, rotating the two top axes together towards the next oriented pair gives limiting ratio $1-\cot(2\pi/N)/\cot(\pi/N)\to1/2$ as $N\to\infty$. The rotation is initially interior. Its $o$ and $\ell$ are $\cos^2 t$ and $\cos^2t+\rho\sin^2t$.

This proves the statement on trees in Theorem~\ref{thm:weights}. A tree
with two rank-two vertices also inherits the sharper constant of
Section~\ref{sec:sharp} by the same transport. The general rank-dependent
estimate of \cite{stability} applies to larger trees. The present
argument uses the restriction to two rank-two flats to give the
stronger coefficient in rank three.

\section{The sharp constant over all weights}\label{sec:sharp}
This section gives the argument for the lower bound of
Theorem~\ref{thm:weights}. Fix
$\lambda_0=.394901404597\ldots$ from Section~\ref{sec:minimum}. At equal
masses the two-interval problem is tight at this value. The main point is
that, among all sides with a given marker mass, the interval has the
largest marker norm, the largest second eigenvalue and the largest tangent
response. The completions of Section~\ref{sec:null} then carry over from
intervals to arbitrary weights, except in the range where the null
direction matters. There we also have to compare the cubic coefficients.

\subsection{Formulas for one side}\label{sec:side}
Consider a side with $N\ge2$ ordinary labels and angles
$a_j=\arctan(w_j/\sigma)$ as in Section~\ref{sec:balance}. Write
$b_j=2a_j$, $z=2x=\sum b_j<\pi$ and $\tau=(2-\mu)/\mu$. Then
$\sum\sin b_j=\tau\sin z$ and $\tau>1$. For $0<\lambda<1$ put
\[
 \theta=\sum_j\arctan\frac{\tan a_j}{\lambda},\quad
 \Psi=\sum_j\frac{\lambda^2\tan a_j}{\lambda^2+\tan^2a_j},\quad
 f=\frac{\cot x\,\sin\theta}{\lambda\cos\theta-\cot x\,\sin\theta}.
\]
The proof of \eqref{eq:finiteg} does not use equal weights. It gives the
first formula below. Differentiation in $\lambda$, with
$\partial_\lambda\theta=-\Psi/\lambda^2$, gives the second.
\[
 \begin{aligned}
 g&=\frac f\mu+\frac1{1-\lambda^2},\qquad
 1+\beta=\frac{\cot x}\mu\sum_j\tan a_j,\\
 k&=\frac{\Psi\tan x\,f^2+f(1+f)+\Psi\cot x\,(1+f)^2/\lambda^2}
 {2\mu\lambda^2}-\frac1{(1-\lambda^2)^2}.
 \end{aligned}                                                     \tag{11}
\]
The last expression for $\beta$ restates Section~\ref{sec:marker}. Let
$\varphi=\arctan(\lambda\tan x)$ and $\omega=\theta-\varphi$. Then
\[
 f=-\frac{\cos\varphi\sin\theta}{\sin\omega}
  =-\cos^2\varphi-\sin\varphi\cos\varphi\cot\omega .               \tag{12}
\]
For fixed angles $\omega$ decreases strictly in $\lambda$ and vanishes at
$\lambda=1$. For $N\ge3$ the next singular pair
satisfies $\omega(\rho)=\pi$. For $N=2$ there is no next pair, $\rho=0$ and
$\omega(\lambda)\to\pi$ as $\lambda\downarrow0$. Hence $\lambda>\rho$ exactly when
$\omega(\lambda)<\pi$.

For an \emph{interval} of the same mass replace the sums by their limits
for many equal small angles, so
$z=\tau\sin z$, $\theta=z/(2\lambda)$, $\Psi=z/2$ and $\sum\tan a_j$
becomes $z/2$. These are the data of Section~\ref{sec:continuous}. Denote
the resulting values by $\beta_c(\mu),\rho_c(\mu),g_c(\mu),\Delta_c(\mu)$.
We also allow mixed data, an interval of length $y$ in the variable $z$
together with finitely many angles.

\begin{proposition}\label{prop:interval}
A side with marker mass $\mu$ satisfies
\[
 \beta<\beta_c(\mu),\qquad \rho\le\rho_c(\mu),\qquad
 g(\lambda)<g_c(\mu;\lambda)\quad(\rho_c(\mu)<\lambda<1).
\]
The functions $\beta_c$ and $\rho_c$ decrease in $\mu$. So does
$g_c(\mu;\lambda)$ wherever $\lambda>\rho_c(\mu)$.
\end{proposition}

\subsection{A trigonometric inequality}\label{sec:trig}
Set $\Lambda(b)=\lambda^2\cos^2(b/2)+\sin^2(b/2)$ and
$\vartheta=y/\lambda+2\arctan(\tan(b/2)/\lambda)$.
\begin{lemma}\label{lem:trig}
For $0<\lambda<1$, $y,b\ge0$ and $y+b\le\pi$,
\[
 G:=(1-\lambda^2)(y+\sin b)\sin(y+b)
 -2\Lambda(b)\bigl(\cos(y+b)-\cos\vartheta\bigr)\ge0 .
\]
\end{lemma}
\begin{proof}
By continuity take $0<y<\pi$. Expansion gives
$G=A+B\cos b+C\sin b$ with
\[
 \begin{aligned}
 A&=(1-\lambda^2)\bigl(\cos y-\cos(y/\lambda)\bigr),\\
 B&=(1-\lambda^2)y\sin y-(1+\lambda^2)\bigl(\cos y-\cos(y/\lambda)\bigr),\\
 C&=(1-\lambda^2)y\cos y+(1+\lambda^2)\sin y-2\lambda\sin(y/\lambda).
 \end{aligned}
\]
Let $p=(1+\lambda)y/(2\lambda)$ and $m=(1-\lambda)y/(2\lambda)$. Then
$0<m<p$, $p-m=y$, $p+m=y/\lambda$ and
$\cos y-\cos(y/\lambda)=2\sin p\sin m$.

\emph{The endpoint $b=0$.} Here $G\ge0$ is equivalent to
$pm\sin(p-m)\ge(p-m)\sin p\sin m$. This is clear if $\sin p\sin m\le0$.
If $p\le\pi$ it follows since $\sin t/t$ decreases on $[0,\pi]$ and is at
most one. If $p>\pi$ and $pm\ge1$, use
$\sin p\sin m\le(1+\cos y)/2=\cos^2(y/2)$ and $\tan(y/2)\ge y/2$. If
$p>\pi$ and $pm<1$, then $m<1/\pi$ and $p<\pi+1/\pi$, so
$\sin p\sin m<0$.

\emph{The endpoint $b=\pi-y$.} Here
$G=2\Lambda(1+\cos\vartheta)\ge0$.

\emph{The interior.} The interval $[0,\pi-y]$ is shorter than $\pi$. Each
of the following conditions therefore bounds $G$ below by an endpoint
value.
\begin{itemize}
\item $A\le0$. Both endpoints lie on one arc where the sinusoid $G-A$ is
nonnegative, and it is concave there.
\item $C\ge0$. Then $G'(0)\ge0$, so $G$ has no interior minimum.
\item $C<0$ and $E:=B\sin y+C\cos y\ge0$. Since $G'(\pi-y)=-E$, the
sinusoid $G'$ is nonpositive at both ends and hence between them.
\end{itemize}
It remains to show $C\ge0$ or $E\ge0$ when $\sin p\sin m>0$. In that case
$p$ and $m$ lie in the same interval $(n\pi,(n+1)\pi)$ since $p-m<\pi$. Put
$j(t)=(\sin t-t\cos t)/t^2$ and $H(t)=(2t-\sin2t)/t^2$. Direct expansion
shows that $C$ and $E$ are positive multiples of, respectively,
\[
 \cos m\,j(p)-\cos p\,j(m)+\sin p\sin m\Bigl(\frac1m-\frac1p\Bigr),
 \qquad H(m)-H(p),
\]
and $H'(t)=4\cos t(\sin t-t\cos t)/t^3$.

Let $n=0$. If $p\le\pi/2$ then $j(p)\ge j(m)$, as
$t^3j'(t)=(t^2-2)\sin t+2t\cos t$ vanishes at zero and has derivative
$t^2\cos t\ge0$. Thus $C\ge0$. If $m\le\pi/2\le p$ all three terms are
nonnegative and $C\ge0$. If $m>\pi/2$ then $H'<0$ on $[m,p]$ and $E\ge0$.

Let $n\ge1$ and let $m'<p'$ be the residues of $m,p$ modulo $\pi$. If
$m'\ge\pi/2$ then again $H'\le0$ on $[m,p]$ and $E\ge0$. Suppose
$m'<\pi/2$. Collecting terms, $C$ is a positive multiple of
\[
 pmy\cos y+m^2\sin p'\cos m'-p^2\cos p'\sin m' .
\]
If $p'\ge\pi/2$ and $y\le\pi/2$ every term is nonnegative. If
$p'\ge\pi/2$ and $y>\pi/2$, multiply $H(m)-H(p)$ by $p^2m^2$. The result is
at least $2pmy-m^2-p^2=2pm(y-1)-y^2$. This is positive since $m\ge\pi$ and
$p\ge3\pi/2$. Finally let $p'<\pi/2$. The displayed expression equals
\[
 y\,[\,pm\cos y-(p+m)\cos p'\sin m'\,]+m^2\sin y .
\]
Here $\cos y=\cos(p'-m')\ge\cos p'$ and $pm>p+m$ since
$(p-1)(m-1)>1$. Thus $C\ge0$.
\end{proof}

\subsection{Proof of the comparison}\label{sec:compare}
\parthead{Replace the labels by one label and an interval}
Let $d(b)=b-\sin b$ and
$D(b)=b/\lambda-2\arctan(\tan(b/2)/\lambda)$, so $d'=1-\cos b$ and
$D'/d'=(1-\lambda^2)/(2\lambda\Lambda)$. The function $d$ is convex with
$d(0)=0$, hence superadditive. Thus there is $b_*$ with
\[
 d(b_*)=\sum_jd(b_j),\qquad \max_jb_j\le b_*\le z .
\]
The mixed side with one angle $b_*$ and an interval of length $z-b_*$ has
the same $z$ and $\tau$, hence the same mass. Since $\Lambda$ increases,
$D'/d'$ and therefore $D/d$ decreases. Consequently
$\sum D(b_j)\ge D(b_*)$. As $\theta=z/(2\lambda)-\frac12\sum D(b_j)$, the
mixed side has the larger $\theta$ and the larger $\omega$. By (12) it
suffices to bound the mixed side: if its $\omega$ is below $\pi$, then so
is the original one, and its $f$ is at least as large.

For $\beta$ use $e(b)=2\tan(b/2)-b$. Now
$e'/d'=1/(2\cos^2(b/2))$ increases, so $\sum e(b_j)\le e(b_*)$ and the mixed
side also has the larger $\beta$ by (11).

\parthead{Shrink the remaining label at fixed mass}
Take a label $b$ and an interval of length $y$, with
$z=y+b$, $T=y+\sin b=\tau\sin z$. Fix $\tau$ and let $b$ decrease to zero.
Put $Q=\sin z-T\cos z$. This is positive since $T\le z$ and
$\sin z-z\cos z>0$ for $0<z<\pi$ when $\cos z\ge0$, and immediately when
$\cos z<0$. Along the path, up to a positive factor,
\[
 db=-Q,\qquad dy=\cos b\sin z-T\cos z,\qquad dz=-(1-\cos b)\sin z .
\]
The sign of $df$ is that of
$2\sin z\,d\theta-\sin2\theta\,dz$. With
$2\,d\theta=dy/\lambda+\lambda\,db/\Lambda$ this equals
\[
 \frac{(1-\cos b)\sin z}{2\lambda\Lambda}
 \Bigl[(1-\lambda^2)Q-2\Lambda(\sin z-\lambda\sin2\theta)\Bigr].
\]
The bracket vanishes at $y=0$. Its derivative in $y$ at fixed $b$ is
$G$ of Lemma~\ref{lem:trig}, with $\vartheta=2\theta$. Hence $f$ does not
decrease along the path. At $b=0$ and small $y$ one finds
$G=(1-\lambda^2)^2y^4/(12\lambda^2)+O(y^6)$. So the bracket is positive
near the interval end and $f$ increases strictly there.

These signs refer to finite $f$. Let $\lambda>\rho_c(\mu)$, so $\omega<\pi$
at the interval end. Follow the path backwards. If $\omega$ first reached
$\pi$ at some point, then $\sin\theta\to-\sin\varphi$ and $f\to+\infty$ as
this point is approached by (12). This contradicts the fact that $f$ does
not increase in this direction. Hence $\omega<\pi$ on the whole path,
$f<f_c$ and $\lambda>\rho$. This proves the bounds on $\rho$ and $g$.

For $\beta$ let $V=y/2+\tan(b/2)$. The sign of $d(V\cot x)$ is that of
$\sin z\,dV-V\,dz$. This equals $\frac12(1-\cos b)\sin z/(1+\cos b)$ times
\[
 (y-\sin y)+\cos b\,(y-2\sin y+y\cos y)+\sin b\,(2-2\cos y-y\sin y).
\]
The last coefficient is
$2\sin(y/2)\,[2\sin(y/2)-y\cos(y/2)]\ge0$. So there is no interior minimum
in $b\in[0,\pi-y]$. The two end values are $y(2+\cos y)-3\sin y\ge0$ and
$\sin y-y\cos y\ge0$, both positive for $y>0$. Thus
$\beta<\beta_c(\mu)$.

\parthead{Dependence on the mass}
For intervals $x$ decreases in $\mu$. By Section~\ref{sec:marker} $\beta_c$
increases in $x$. With $\theta=x/\lambda$ the angle $\omega$ increases in
$x$, since
\[
 \partial_x\omega=\frac{(1-\lambda^2)\cos^2x}
 {\lambda(\cos^2x+\lambda^2\sin^2x)} ,
\]
so $\rho_c$ increases in $x$ too. For $g_c$ let $p=\theta+x$ and
$m=\theta-x$. Then $\lambda=(p-m)/(p+m)$. Differentiating $f/\mu$ with
$2/\mu=1+2x/\sin2x$ shows that $\partial_xg_c$ is a positive multiple of
\[
 \lambda(m\sin^2p+p\sin^2m)-\sin(p-m)\sin p\sin m .
\]
This is positive if $\sin p\sin m\le0$. Otherwise $p,m$ lie in one interval
$(n\pi,(n+1)\pi)$ since $p-m=2x<\pi$. Dividing by $\sin^2p\sin^2m$, we need
\[
 \int_m^p\frac{dt}{\sin^2t}\le
 \frac{p-m}{p+m}\Bigl(\frac p{\sin^2p}+\frac m{\sin^2m}\Bigr).
\]
The function $\Phi(v)=v/\sin^2\sqrt v$ is convex on each such interval,
because
\[
 \Phi(v)=1+\sum_{n\ge1}\frac{2v(v+n^2\pi^2)}{(v-n^2\pi^2)^2}
\]
and each summand has second derivative
$12n^2\pi^2(v+n^2\pi^2)/(v-n^2\pi^2)^4>0$. Bound $\Phi(t^2)$ by the chord on
$[m^2,p^2]$, divide by $t^2$ and integrate. The two integrals are
$(p-m)^2/m$ and $(p-m)^2/p$, and the result is the displayed inequality.
This proves Proposition~\ref{prop:interval}.\hfill$\square$

\subsection{Near the interval}\label{sec:nearinterval}
From now on $\lambda=\lambda_0$. Let $\eps=\log(g_c(\mu)/g)>0$ be the loss
of a side relative to the interval of the same mass. If $B=0$ on a side,
put $\eps=\infty$. The coefficient $\Delta$ is defined in
Section~\ref{sec:null}.
\begin{lemma}\label{lem:near}
If $.36\le\mu\le.68$ and $\eps<.22$ then
$|\Delta-\Delta_c(\mu)|\le5\eps$.
\end{lemma}
\begin{proof}
An interval test shows that one label with $b=.7$ and the interval that
completes it to mass $\mu$ have loss at least $.22$. By
Section~\ref{sec:compare} the loss increases with $b_*$. Hence all
$b_j\le b_*<.7$ and $\delta:=\sum d(b_j)<d(.7)<.0558$.

Let $P(b)=b/2-\lambda^2\sin b/(2\Lambda)$, so
$\Psi=z/2-\sum P(b_j)$. With $v=1/\Lambda$ one has
\[
 \frac{D'}{d'}=\frac{1-\lambda^2}{2\lambda}\,v,\qquad
 \frac{P'}{d'}=\frac{\lambda^2}2v^2+\frac{1-\lambda^2}4\,v .
\]
Thus $\sum D(b_j)/\delta$ and $\sum P(b_j)/\delta$ are given by the first two
moments $v_1,v_2$ of a probability measure for $v$ on
$[1/\Lambda(.7),\lambda^{-2}]\subset[3.91,6.4126]$. Since $D/d$ decreases,
$v_1\ge4.70$. Also
$v_1^2\le v_2\le v_1^2+(6.4126-v_1)(v_1-3.91)$.

Keep $\mu,v_1,v_2$ fixed and replace $\delta$ by $t\delta$, $0\le t\le1$.
Define $z$ by $z-t\delta=\tau\sin z$ and
\[
 \theta=\frac z{2\lambda}-\frac{(1-\lambda^2)v_1}{4\lambda}\,t\delta,\qquad
 \Psi=\frac z2-\Bigl(\frac{\lambda^2v_2}2+\frac{(1-\lambda^2)v_1}4\Bigr)t\delta .
\]
Formulas (11) then define $g$ and $\Delta$ along the path. It starts at the
interval and ends at the given side. The second interval test covers
$1.85\le z\le2.58$, $0\le\delta\le.0558$ and $4.70\le v_1\le6.4126$ wherever
the mass is in $[.36,.68]$, at the two extreme values of $v_2$. It verifies
$g>0$, $\partial_tg<0$ and $|\partial_t\Delta|<5\,\partial_t\eps$. The last
condition is affine in $v_2$ after multiplication by $g^{5/2}$, so the
extreme values suffice. Integration gives the claim.
\end{proof}

\subsection{The lower bound}\label{sec:sharpbound}
Take balanced sides of masses $\mu_1\le\mu_2$, with
$\mu_1+\mu_2=1+q$ and $0\le q<1$. Here $q=0$ without a retained point and
$q$ is as in Section~\ref{sec:retained} otherwise. Expansion (3) holds with
the extra term $-q\,u_1^2u_2^2$. By that section its cost is purely even
and at most $E_0^2/4<.00061$. Compare with the intervals of masses
\[
 (\nu_1,\nu_2)=(\mu_1,1-\mu_1)\ \text{ if }\mu_1\le1/2,\qquad
 (\nu_1,\nu_2)=(1/2,1/2)\ \text{ otherwise}.
\]
Then $\nu_i\le\mu_i$. Put $h=1/2-\nu_1$ and
$\eps_i=\log(g_c(\nu_i)/g_i)$, $L=\eps_1+\eps_2$. By
Proposition~\ref{prop:interval} $\beta_i\le\beta_c(\nu_i)$,
$\rho_i\le\rho_c(\nu_i)$ and $\eps_i>0$.

\parthead{Odd parts}
The cost $O_i$ of Section~\ref{sec:null} increases in $\beta_j$ and $r_i$.
Since $\mu_j\ge1-\mu_i$, it is at most its value for intervals of masses
$\mu_i,1-\mu_i$. That value is below $.154$ by Section~\ref{sec:intervals}.

\parthead{Even parts away from the null direction}
The cost $A_0$ and $\chi_0$ also increase in every $\beta_i,r_i$. For
$\nu_1\le.30$ Section~\ref{sec:intervals} gives $\chi_0<.9$ and $A_0<.12$.
For $\nu_1\ge.30$ use $\chi$ itself in place of $\chi_0$. This is allowed
since $u_i^2\le g_iR_i(z_i)$. By the definition of $L$,
$\chi=\chi_c\,e^{-L/2}$ where $\chi_c$ belongs to the two intervals. The
resulting cost, increased by $.00061$, is below $\lambda_0^2$ if
$\nu_1\le.36$, and also if $\nu_1\ge.36$ and $L\ge.22$. These are
one-variable interval tests.

\parthead{Even parts near the null direction}
Now let $.36\le\nu_1\le1/2$ and $L<.22$. Interval tests give
$-\partial_\mu\log g_c>.8$ on $[.36,.68]$ and
$g_c(.68)<e^{-.22}g_c(.64)$. Since $\nu_i\le.64$ and
$g_c(\mu_i)\ge g_i\ge e^{-.22}g_c(\nu_i)$, both $\mu_i<.68$. By (9)
\[
 |\Delta_c(\mu_i)-\Delta_c(\nu_i)|\le4(\mu_i-\nu_i)
 \le5\log\bigl(g_c(\nu_i)/g_c(\mu_i)\bigr).
\]
Together with Lemma~\ref{lem:near} this yields
$|\Delta_i-\Delta_c(\nu_i)|\le5\eps_i$. Using (9) and
Section~\ref{sec:minimum} once more,
\[
 |\Delta_1-\Delta_2|\le8h+5L,\qquad |\Delta_1+\Delta_2|\le3+5L\le4.1,
 \qquad \log\chi\le-3h^2-L/2=:-\eta .
\]
By the Cauchy--Schwarz inequality
$(8h+5L)^2\le(\frac{64}3+50L)\eta\le32.34\,\eta$. Since
$\eta\le.1688$ and $\eta/(1-e^{-\eta})$ increases, (8) gives
\[
 A_\parallel\le\beta_1\beta_2\Bigl[\frac{32.34\,\eta}{2(1-e^{-\eta})}
 +\frac{4.1^2}2\Bigr]<26.2\,\beta_1\beta_2 .
\]
The factor $1+j_i\sqrt{\beta_i}\le2.21$ of Section~\ref{sec:minimum} uses
only $r_i<1/9$. The remaining interval test gives
$A_\perp+26.2\,\beta_1\beta_2+.00061<\lambda_0^2$ for the two intervals.
The left side increases in $\beta_i,r_i$, so the bound holds for the given
sides.

If $B_i=0$ for some $i$, then $\chi=0$. Use the even bound away from the
null direction with $L=\infty$, without forming $Y_i$ or $\Delta_i$.
In every case $M\ge0$ at $\lambda_0$, and (1) gives the following.
\highlight{For all positive weights,
$H(p)/H(u)\le\lambda_0+(1-\lambda_0)\ip pu$.}
For given weights all inequalities used are strict and $\chi<1$. By
continuity $M\ge0$ holds for some $\lambda<\lambda_0$, so
$C_*>1-\lambda_0$. Theorem~\ref{thm:limit} at $R=1$ shows that the constant
cannot be increased. This proves the estimates of Theorem~\ref{thm:weights}.

\parthead{The tests}
All use 96- or 192-bit Arb balls and closed rational boxes. They are run by
\texttt{sharp\_check.py}.
\begin{center}
\begin{tabular}{@{}llrr@{}}
\toprule
Range & Test & Boxes & Max.\ depth\\
\midrule
$\nu_1\in[.30,.36]$ & even cost with $\chi_c$ & 12 & 5\\
$\nu_1\in[.36,.50]$ & even cost with $\chi_ce^{-.11}$ & 52 & 7\\
$\nu_1\in[.36,.50]$ & $A_\perp+26.2\,\beta_1\beta_2+.00061<\lambda_0^2$ & 75 & 7\\
$\mu\in[.36,.68]$ & loss at least $.22$ at $b=.7$ & 490 & 9\\
$\mu\in[.36,.68]$ & $-\partial_\mu\log g_c>.8$ & 8 & 4\\
$(z,\delta,v_1)$ & $|\partial_t\Delta|<5\,\partial_t\eps$ & 91{,}081 & 13\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Two equal unit blocks}\label{sec:equalblocks}
\begin{proposition}\label{prop:equal}
Let $m=n\ge4$ with unit weights and let $\lambda_T$ be the root in
Proposition~\ref{prop:tangent}. Then $C_*=1-\lambda_T$. The value is
approached only at $u$ and is not attained. As $m\to\infty$
\[
 C_*=1-\lambda_0+\frac{c_0}{(m-1)^2}+O(m^{-4}),\qquad
 1.0216390036<c_0<1.0216390037 .
\]
\end{proposition}
\begin{proof}
Let $N=m-1$. Both marker masses are $1/2$ and the two sides agree. At
$\lambda_T$ we have $\chi=1$ and $\Delta_1=\Delta_2$, so the first summand
in (8) is omitted and the costs are
\[
 O=\beta\Bigl[\tfrac12+r+\frac{(\lambda_T/\sqrt2+r)^2}{\lambda_T^2-r}\Bigr],
 \qquad
 A=2\beta\Bigl[r+\frac{(1+j\sqrt\beta)^2r^2}{\lambda_T^2-r}\Bigr]
 +\beta^2\Delta^2 .
\]
It suffices that both are below $\lambda_T^2$. Then $M\ge0$ and (1) is
strict away from $u$, while Proposition~\ref{prop:tangent} gives the upper
bound. For $3\le N\le15$ enclosures of the angle, of $\rho$ and of the root
verify the two inequalities from (11).

For $N\ge16$ an interval test in $1/N\in[0,1/16]$ gives
$(1+\lambda)g(\lambda)>1$ at $\lambda=.388$. Hence
$.388<\lambda_T<\lambda_0$. By Proposition~\ref{prop:interval} we may use
$\beta_c(1/2)$ and $r_c(1/2)$ in $O$ and in the first part of $A$. At the
root $g=1/(1+\lambda_T)$. Since $k\le g/(\lambda_T^2-r)$,
\[
 j^2\le\frac{1+\lambda_T}{\lambda_T^2-r},\qquad
 -1\le\Delta/\sqrt g\le rj^2-1 .
\]
The factor $j\sqrt\beta$ is at most
$(2\lambda_T^2-r)/(2\lambda_T\sqrt{\lambda_T^2-r})$ as in
Section~\ref{sec:minimum}. With these bounds the two inequalities hold for
all $\lambda_T\in[.388,.3952]$.

For the expansion the $N$ equal angles have $\delta=Nd(z/N)=z^3/(6N^2)+O(N^{-4})$,
and $\sum D=(1-\lambda^2)\delta/(2\lambda^3)+O(N^{-4})$. Let $\dot f$ be the
derivative of $f$ in $\delta$ at the interval of mass $1/2$, with
$z-\delta=3\sin z$ and
$\theta=z/(2\lambda)-(1-\lambda^2)\delta/(4\lambda^3)$. Differentiating
$(1+\lambda)g=1$ and using $\partial_\lambda g=-2\lambda k$ gives
\[
 c_0=-\frac{z^3}6\cdot
 \frac{2(1+\lambda_0)\dot f}{2\lambda_0k(1+\lambda_0)-1/(1+\lambda_0)} .
\]
Everything is analytic in $N^{-2}$ near zero, which gives the error term.
\end{proof}
For $N=5$ the root is the quartic root of Section~\ref{sec:quartic}.

\section{Computation and scope}\label{sec:verification}
The variational formula, the finite equality statements and the limiting
estimates have different computational requirements. In each case the
underlying inequalities are given in the preceding sections. The
accompanying programs reproduce the polynomial and interval checks.
\begin{description}[style=nextline,font=\sffamily\bfseries]
\item[Finite cuts.]
\texttt{gluing\_check.py} verifies the residual algebra and symmetric
quartic with rational enclosures. It includes weaker auxiliary estimates
as cross-checks. \texttt{weighted\_check.py} checks the polynomial and
square-completion bounds for $11/20$, including the retained point.
\texttt{asymmetric\_check.py} verifies the algebraic isolation, evaluates
the ordered determinants, and checks the rounded frame and the first
plot against the manuscript source.
\item[Limit and strict separation.]
\texttt{limit\_check.py} uses 192-bit Arb ball arithmetic for the sign
covers, the symmetric root and local expansion, and the second plot.
\texttt{bracket.py} bounds the curve at specified rational ratios.
\texttt{gap\_check.py} checks a cover for the uniform tangent error.
\texttt{tail\_check.py} verifies identities and coefficients in the
small-mass expansion. \texttt{sharp\_check.py} verifies the identities and
interval tests of Section~\ref{sec:sharp}. In the interval tests any
floating-point guesses are only proposals. Strict inequalities must hold for the entire box.
\item[Additional numerical tests.]
\texttt{frame\_check.py} compares generalized Hessians built from actual
minors with the scalar response for several finite sizes.
\texttt{controls.py} evaluates highly unequal weights, retained points
and limiting trial curves. \texttt{sharp\_controls.py} compares formulas
(11) with matrix spectra, random sides with intervals, and tangent
coefficients at random weights with the sharp constant. These numerical
tests illustrate the formulas.
The universal bounds use the analytic arguments and sign certificates.
\end{description}

For a general finite unequal pair or a prescribed limiting ratio, the
variational description need not give a closed form. In particular
the comparison at symmetry and the endpoint estimates do not assert
monotonicity of the entire limiting curve.

\processnote

\end{document}